\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Constant-Rate Passive Quantum Memories Survive Thermal Noise and Perturbations Exponentially Long},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\title[Constant-rate passive quantum memories]{Constant-Rate Passive Quantum Memories Survive Thermal Noise and Perturbations Exponentially Long}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25348896}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/QCMQU.XXLGN}{mathpreprints.org/QCMQU.XXLGN}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that any family of asymptotically good, bounded-degree binary CSS quantum locally testable codes on $n$ qubits is a constant-rate passive quantum memory that survives low-temperature thermal noise and weak static perturbations with no active error correction. Below a positive temperature threshold, suppose we add any few-body perturbation whose global norm is below a constant per-qubit threshold that does not depend on temperature down to zero temperature. When we decode with the fixed minimum-weight decoder (an ideal map, not claimed efficient), we recover bare codewords on all $\Theta(n)$ logical qubits to exponentially small diamond-norm error for exponentially long times, and for low-syndrome noisy inputs we get the same stability relative to initial decoding. Our results cover Heisenberg-filtered dynamics, the Gaussian and shifted-Metropolis Chen--Kastoryano--Gily\'en (CKG) quantum Gibbs samplers, and zero-temperature unitary evolution, giving unconditional constant-rate memories, exponential mixing-time lower bounds, exponentially small KMS gaps, and an extension to any bounded-degree stabilizer code whose Pauli energy barrier is linear. The proofs use no cluster expansions.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/QCMQU.XXLGN}{mathpreprints.org/QCMQU.XXLGN} and \href{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/main/timestamps}{timestamp proofs}):\\
2026-12-17, 21:42 UTC --- v1: \href{https://doi.org/10.5281/zenodo.25348896}{doi:10.5281/zenodo.25348896} (latest \href{https://doi.org/10.5281/zenodo.25348895}{25348895}) \textperiodcentered{} \href{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/v1}{GitHub v1} \textperiodcentered{} \href{https://mathpreprints.org/QCMQU.XXLGN/mv1/}{mv1}\\
2026-12-17, 23:23 UTC --- v2: \href{https://doi.org/10.5281/zenodo.25361983}{doi:10.5281/zenodo.25361983} \textperiodcentered{} \href{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.03661v1}{Hexagon 2612.03661v1} \textperiodcentered{} \href{https://mathpreprints.org/QCMQU.XXLGN/mv2/}{mv2}\\
2026-12-19, 23:30 UTC --- v3: \href{https://doi.org/10.5281/zenodo.25432660}{doi:10.5281/zenodo.25432660} \textperiodcentered{} \href{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://hexagonmath.org/2612.03661v2}{Hexagon 2612.03661v2} \textperiodcentered{} \href{https://mathpreprints.org/QCMQU.XXLGN/mv3/}{mv3}\\
\relax 2026-12-23, 11:00 UTC --- v5: \href{https://doi.org/10.5281/zenodo.25452022}{doi:10.5281/zenodo.25452022} \textperiodcentered{} \href{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/v5}{GitHub v5} \textperiodcentered{} \href{https://mathpreprints.org/QCMQU.XXLGN/mv4/}{mv4}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_constant-rate-robust-passive-quantum-memory/tree/v5/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-19-000330&version=2}). 11 of 12 checked statements are proved unconditionally (Theorems~\ref{thm:main-local}, \ref{thm:main-filtered} and~\ref{thm:main-barrier}, and the three parts of Theorem~\ref{thm:instantiation} for every family of codes with the properties stated in~\cite[Theorem~1.2]{CHLT26}), and 1 (Theorem~\ref{thm:instantiation} with the existence of such a family) is proved from~\cite[Theorem~1.2]{CHLT26} passed as a theorem input (not formalized in Lean, and not a custom Lean axiom). The words ``explicit, polynomial-time computable'' in Theorem~\ref{thm:instantiation} and the second code family~\cite[Theorem~4.14]{GGJ26} are not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A central question in quantum many-body physics and quantum information theory is whether a spin Hamiltonian with bounded-degree, few-body interactions can passively protect encoded quantum information at nonzero temperature. In a passive memory we perform no active syndrome measurements, no feedback, and no classical decoding during storage, though the stored state has to survive a thermal bath at temperature $T = \beta^{-1} > 0$ and arbitrary weak static perturbations $V$ of the ideal stabilizer Hamiltonian $H_0$~\cite{AE15,BHM10,DKLP02,RPBK26}. Classical ferromagnets protect a bit passively since flipping a macroscopic domain crosses a diverging free-energy barrier. In a quantum memory we protect conjugate logical observables ($X$ and $Z$), and more generally entanglement with an arbitrary external reference register, against thermal excitations and coherent noncommuting perturbations at once.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{fig1_phase_diagram.pdf}
\caption{Schematic $(T, \varepsilon)$ phase diagram for good qLTC Hamiltonians ($k = \Theta(n)$, $H = H_0 + V$ with $\|V\| \le \varepsilon n$; constants not to scale). (a)~Previously known for good qLTCs: below $T^* = 1/\beta^*$,~\cite[Theorem~S\,III.4 and Eq.~(S70)]{RPBK26} proves exponential slow mixing (without decoded storage) below $g^*(T) \propto e^{-\Omega(1/T)} \to 0$, while~\cite[Theorem~3.3]{Luc26} preserves dressed logicals at $T = 0$ under local-strength perturbations for times exponential in the confinement length. (b)~Now known (prior results plus Theorems~\ref{thm:main-local}--\ref{thm:instantiation} of this paper): our proved rectangle $[0, T_0] \times [0, \varepsilon_0]$ ($T_0 = \lambda/(2\log 2)$, $\varepsilon_0 = \lambda/4$, $\lambda = s d_0/80$) is overlaid on the retained prior regions of~\cite{RPBK26,Luc26}, which remain valid; inside this rectangle we prove full-register passive storage to diamond-norm error $e^{-cn}$ for $t \le e^{cn}$ under local Markovian and exact CKG dynamics (size cutoff uniform in $T$ for Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered}(a), fixed-$T$ cutoff $n_2(\beta)$ for Theorem~\ref{thm:main-filtered}(b), and closed unitary storage at $T = 0$ by Theorem~\ref{thm:main-filtered}(c)). Relative numerical scales of $T_0, \varepsilon_0$ versus $T^*, g^*(T)$ and the $T=0$ threshold of~\cite{Luc26} are uncompared, so both prior regions are drawn schematically extending beyond $[0, T_0] \times [0, \varepsilon_0]$; only the qualitative advance---especially the non-vanishing threshold $\varepsilon_0$ as $T \to 0$---is compared. Cluster expansions gave $\beta$-uniform thresholds for $O(1)$ or $o(n)$ codes~\cite{DRLV26,LMF26} and for thermal stability with sub-exponential mixing lower bounds in constant-rate 4D hypergraph-product codes~\cite{YLKR26}, leaving good qLTCs open.}\label{fig:phase-diagram}
\end{figure}

Prior rigorous work on passive quantum storage and thermal phase stability has treated several distinct regimes. These include unperturbed commuting Hamiltonians~\cite{BDL26,DKLP02,HGL24}, stability along the $T = 0$ or $V = 0$ axes~\cite{BHM10,Hay26}, and closed-system unitary evolution~\cite{DRLV26,Luc26}. Other papers establish cluster-expansion stability for codes that are locally erasable, metacheck-sound, or four-dimensional hypergraph products~\cite{DRLV26,LMF26,YLKR26}, or prove bottleneck slow-mixing bounds for good expanding CSS codes with a threshold $g^*(\beta) \to 0$ as $T \to 0$~\cite{RPBK26}. In Figure~\ref{fig:phase-diagram} and Table~\ref{tab:comparison} we summarize what was known for good quantum locally testable codes (qLTCs), and in Section~\ref{sec:lit-comparison} we give a fuller comparison.

\begin{table}[t]
\centering
\footnotesize
\caption{Comparison with prior works on passive quantum memory and thermal stability. Here ``unif.\ in $\beta$'' denotes a perturbation threshold independent of $\beta$ down to $T = 0$ (up to $\beta \le n^{c_\beta}$ in~\cite{YLKR26}), $g^*(\beta) \to 0$ is the sufficient choice of~\cite[Eq.~(S70)]{RPBK26}, $\ell$ is the confinement length in~\cite{Luc26}, and $\diamond$ denotes diamond norm. In this work, $k = \Theta(n)$ holds for good qLTCs (Theorems~\ref{thm:main-local}--\ref{thm:instantiation}) and $k \ge 1$ holds for general linear-barrier stabilizer codes (Theorem~\ref{thm:main-barrier}).}\label{tab:comparison}
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.96in}>{\raggedright\arraybackslash}p{0.70in}>{\raggedright\arraybackslash}p{1.02in}>{\raggedright\arraybackslash}p{1.08in}>{\raggedright\arraybackslash}p{1.34in}@{}}
\toprule
Work & Code class & Logical $k$ & $V \neq 0$ \& $T > 0$ & Dynamics & State / time / metric \\
\midrule
\cite{HGL24} & Expander HGP & $\Theta(n)$ & $V = 0$ & Local Gibbs & Thermal; $t_{\mathrm{mix}} \ge e^{\Omega(\sqrt{n})}$ \\
\cite{RPBK26} & Good CSS / barrier & $\Theta(n)$ & Yes ($g^*(\beta) \to 0$) & Local (fast-decay quasi-local) & Bottleneck exp.\ mixing \\
\cite{BDL26,Hay26} & 3D recursive BDL & $O(1)$ & $V{=}0$ or $T{=}0$ & Davies / unitary & $\ge e^{\Theta(n^\eta)}$; superpoly ($T{=}0$) \\
\cite{LMF26} & 4D toric / erasable & $O(1)$ & Yes (unif.\ in $\beta$) & Local, Gaussian CKG & Thermal encoding; $e^{\Omega(n^{1/4})}$; $\diamond$ \\
\cite{DRLV26} & Metacheck sound & Any ($o(n)$) & Yes (unif.\ in $\beta$) & Equilibrium / unitary & Dressed Gibbs expectation \\
\cite{YLKR26} & 4D toric / HGP & $\Theta(n)$ (HGP) & Yes (unif.\ in $\beta$) & Local (bottleneck) & Conditioned Gibbs; sub-exp.\ LB \\
\cite{Luc26} & Linear-conf.\ qLDPC & $\Theta(n)$ & $T = 0$, local $V$ & Closed unitary & Dressed operators; $e^{\Omega(\ell)}$ \\
\textbf{This work} & \textbf{Good qLTC / lin.\ $E_{\mathrm{bar}}$} & $\mathbf{\Theta(n)}$\textbf{; $\ge 1$} & \textbf{Yes (unif.\ in $\beta$)} & \textbf{Local, CKG, unitary} & \textbf{Bare/noisy; $e^{cn}$; $\diamond$} \\
\bottomrule
\end{tabular}
\end{table}

In this paper we prove that any family of asymptotically good, bounded-degree binary CSS qLTCs~\cite{AE15,DLV24} gives an unconditional, constant-rate ($k = \Theta(n)$) passive quantum memory across $(T, \varepsilon) \in [0, T_0] \times [0, \varepsilon_0]$ (Figure~\ref{fig:phase-diagram}). Explicit polynomial-time computable families of such qubit codes were constructed by Chen, Huang, Liu, and Tang~\cite[Theorem~1.2]{CHLT26} and by Gay and Granha~Jeronimo~\cite[Theorem~4.14]{GGJ26}. If we start from bare codewords (or from inputs subjected to low-weight Pauli-span pre-storage noise) and decode with the fixed unperturbed minimum-weight CSS decoder, then we obtain full-register diamond-norm error at most $e^{-cn}$ for all times $t \le e^{cn}$. For arbitrary noisy preparations whose output states are supported in the macroscopic low-energy subspace $\operatorname{ran}(P_{\lambda/2})$, the evolved channel stays within $e^{-cn}$ of the initial decoded map $\mathcal{D} \circ \mathcal{F}$.

The perturbation threshold $\varepsilon_0 = \lambda/4$ and the decay exponent $c$ are independent of temperature down to $T = 0$. In Theorem~\ref{thm:main-local} and Theorem~\ref{thm:main-filtered}(a) the minimal system size is uniform in $T \in (0, T_0]$ as well, whereas for the exact CKG samplers of Theorem~\ref{thm:main-filtered}(b) it depends on the fixed temperature $T$. In Section~\ref{sec:barrier} we also show that global soundness and the CSS structure are not needed: any bounded-degree stabilizer code with $k \ge 1$ and a linear Pauli energy barrier $E_{\mathrm{bar}} \ge b n$ obeys the same storage bounds under a fixed unperturbed reachability decoder. We make no claim that either decoder is computationally efficient, since each is an ideal recovery map whose accuracy shows that the logical information is preserved.

In our proofs we use no spacetime cluster expansions and no local-erasure geometry. Instead we combine three elementary operator-theoretic steps.
\begin{enumerate}
    \item \emph{Local commutation on low-energy states.} Since the code has global qLTC soundness, the entire macroscopic low-energy subspace $\operatorname{ran}(P_h)$ of $H_0$, where $P_h = \mathbf{1}\{H_0 \le hn\}$, lies strictly inside the uniquely decodable ball of radius $d/2$. In Section~\ref{sec:syndrome} we show that the Heisenberg-picture decoder $D = (\mathcal{D}^\dagger \otimes \mathrm{id}_R)(A)$ commutes identically on $P_h$ with any operator that has bounded support (compare the one-sided identity in~\cite[Appendix~C]{LMF26} and the two-sided compressed commutator identity in~\cite[Proposition~5.7(ii)]{Hay26}). If we assume only a linear Pauli energy barrier, then in Section~\ref{sec:barrier} we prove the same identity for our reachability decoder $\mathcal{D}_{\mathrm{reach}}$.
    \item \emph{Comparison of spectral projections.} Since $V$ has $H_0$-bandwidth at most $B = O(1)$ (coupling only $H_0$-eigenspaces whose energies differ by at most $B$), in Section~\ref{sec:windows} we iterate the rectangular Sylvester equation across an energy gap $\lambda n$. That iteration gives us $\max\{\|(I-P_b)Q_a\|, \|(I-Q_b)P_a\|\} \le e^{-\eta n}$ for all $n \ge 1$ on entire subspaces in either direction (compare the single-eigenstate bound in~\cite[Lemma~S\,III.3]{RPBK26}), where no Hilbert-space dimension prefactor appears and nothing depends on $\beta$.
    \item \emph{Low-energy compression and commutator propagation.} In Section~\ref{sec:local} we first compress the physical marginal of any bare or $P_{\lambda/2}$-noisy initial state onto a low $H$-window $Q_{3\lambda/2}$, and we dominate that compressed operator by $e^{3\beta\lambda n/2} e^{-\beta H}$. Since the window overlap is additive rather than multiplied by $e^{\Omega(\beta)n}$ (unlike the bottleneck estimate in~\cite{RPBK26}), our threshold $\varepsilon_0$ is independent of $\beta$, and we derive time-uniform energy confinement for any Gibbs-preserving CPTP evolution even if it is neither reversible nor time-independent. In Section~\ref{sec:filtered} we pair our confinement bound with Duhamel commutator bounds, contour shifts, and an energy-basis integral identity for the coherent term so that we cover Heisenberg-filtered generators and the exact KMS-detailed-balance CKG quantum Gibbs samplers~\cite{CKG25} (Gaussian and shifted-Metropolis).
\end{enumerate}

\subsection{Setup and main results}\label{sec:main-results}

We let $\mathcal{Q} = \mathrm{CSS}(H_X, H_Z) = [[n, k, d]]$ be a binary CSS stabilizer code on $n$ physical qubits whose Hilbert space is $\mathcal{H}_{\mathrm{phys}} = (\mathbb{C}^2)^{\otimes n}$. Its parity-check matrices $H_X \in \mathbb{F}_2^{m_X \times n}$ and $H_Z \in \mathbb{F}_2^{m_Z \times n}$ have no zero rows and obey $H_X H_Z^T = 0$, so we have $m = m_X + m_Z$ check generators $\{C_a\}_{a=1}^m$ where each $C_a$ is an $X$-type or $Z$-type Pauli string with $C_a^2 = I$ and $[C_a, C_b] = 0$. Throughout we assume three properties.
\begin{enumerate}
    \item[(Q1)] \emph{Bounded check weight and combined qubit incidence.} Every row of $H_X$ and $H_Z$ has Hamming weight $\le w$, and every qubit lies in $\le \Delta$ checks across $H_X$ and $H_Z$ combined, where $w, \Delta \ge 1$ are constants independent of $n$.
    \item[(Q2)] \emph{Constant rate and linear distance.} We have $k \ge R_0 n$ and $d \ge d_0 n$ for constants $R_0, d_0 > 0$.
    \item[(Q3)] \emph{Global linear soundness.} We let $H_0 = \sum_{a=1}^m \frac{I - C_a}{2}$ be the unnormalized violated-check Hamiltonian. Every feasible syndrome $j = (j_Z, j_X)$ satisfies $\mathrm{wt}(E_j) \le |j|/s$ for a constant $s > 0$ independent of $n$, where $E_j$ is a minimum-weight Pauli string whose syndrome is $j$ and $|j|$ is the eigenvalue of $H_0$ on sector $j$.
\end{enumerate}
By Proposition~\ref{prop:qltc-soundness}, the standard normalized qLTC soundness inequalities
\[
    \frac{|H_X x|}{m_X} \ge \rho\,\frac{\mathrm{dist}(x, \ker H_X)}{n},
    \qquad
    \frac{|H_Z z|}{m_Z} \ge \rho\,\frac{\mathrm{dist}(z, \ker H_Z)}{n}
\]
together with (Q1)--(Q2) imply (Q3) whenever $d \ge 2$ (which holds if $n \ge 2/d_0$). We get $s = \rho R_0 / w$ in general, and we get $s = \rho c_m$ whenever $\min(m_X, m_Z) \ge c_m n$. In Section~\ref{sec:syndrome} we also show that the all-state operator inequality of~\cite{GGJ26} implies (Q3) in the same way.

We let $\mathcal{E}_{\mathrm{enc}} : \mathcal{B}(\mathcal{H}_{\mathrm{log}}) \to \mathcal{B}(\mathcal{H}_{\mathrm{phys}})$ be the bare isometric encoding into the unperturbed code space $\mathcal{C} = \ker H_0 \cong \mathcal{H}_{\mathrm{log}} = (\mathbb{C}^2)^{\otimes k}$, and we let $\mathcal{D} : \mathcal{B}(\mathcal{H}_{\mathrm{phys}}) \to \mathcal{B}(\mathcal{H}_{\mathrm{log}})$ be the fixed unperturbed minimum-weight CSS syndrome decoder in Definition~\ref{def:decoder}. We study a perturbed Hamiltonian
\begin{equation}\label{eq:perturbed-H}
    H = H_0 + V, \qquad V = \sum_{|X| \le r} v_X,
\end{equation}
where $V = V^\dagger$ is a sum of Hermitian terms $v_X$ that act on $\le r$ qubits and satisfy the global norm bound $\|V\| \le \varepsilon n$. If a perturbation $V = \sum_{1 \le |X| \le r} v_X$ has no empty-support scalar term and obeys $\sup_{i \in [n]} \sum_{X \ni i} \|v_X\| \le \varepsilon$, then it satisfies $\|V\| \le \varepsilon n$. At inverse temperature $\beta > 0$ we write $\sigma_\beta = e^{-\beta H}/\operatorname{Tr}(e^{-\beta H})$ for the perturbed Gibbs state, and we denote the spectral projections by $P_a = \mathbf{1}\{H_0 \le a n\}$ and $Q_a = \mathbf{1}\{H \le a n\}$. Throughout we write $\log$ for the natural logarithm.

\begin{theorem}[Constant-rate robust passive quantum memory under local Markovian dynamics]\label{thm:main-local}
Let $\{H_0^{(n)}\}$ be a family of CSS stabilizer Hamiltonians satisfying \textup{(Q1)--(Q3)} with uniform constants $w, \Delta, R_0, d_0, s > 0$, and fix integers $r, r_{\mathrm{dyn}} \ge 1$ and polynomial-rate constants $K_0, \alpha_0 > 0$. Set $r_* = \max(r, r_{\mathrm{dyn}})$, $B = \max(1, r_* \Delta)$, $h = s d_0 / 5$, $\lambda = h / 16$, $\eta = (\lambda \log 2)/(2B)$, $\kappa_0 = \min\{\eta, \log 2\}$, and $c = \kappa_0 / 8$. With the explicit thresholds
\[
    \varepsilon_0 = \frac{\lambda}{4}, \qquad \beta_0 = \frac{2 \log 2}{\lambda}
\]
(where $\varepsilon_0$ is independent of $\beta$), there exists $n_0 = n_0(d_0, s, r_*, \Delta, K_0, \alpha_0) < \infty$ such that for every $n \ge n_0$, every perturbation $V$ as in~\eqref{eq:perturbed-H} with $\|V\| \le \varepsilon n$ and $\varepsilon \le \varepsilon_0$, every $\beta \ge \beta_0$, and every absolutely continuous CPTP evolution $\{\mathcal{E}_{0\to t}\}_{t \ge 0}$ generated by a time-dependent local Markovian master equation $\partial_t \rho_t = \mathcal{L}_t(\rho_t)$ satisfying:
\begin{enumerate}
    \item[\textup{(i)}] \emph{Gibbs stationarity:} $\mathcal{L}_t(\sigma_\beta) = 0$ for almost every $t \ge 0$ (with no reversibility or detailed-balance assumption);
    \item[\textup{(ii)}] \emph{Local Lindblad structure with polynomial rate:} $\mathcal{L}_t(\rho) = -i[\gamma_{\mathrm{coh}}(t) H, \rho] + \sum_{\alpha} \mathcal{L}_{t,\alpha}(\rho)$, where $|\gamma_{\mathrm{coh}}(t)| \le K_0 n^{\alpha_0}$, each trace-annihilating superoperator $\mathcal{L}_{t,\alpha}$ acts on a subset $S_\alpha$ of at most $r_{\mathrm{dyn}}$ qubits (written as a finite sum $\mathcal{L}_{t,\alpha}(\tau) = \sum_\mu T_{t,\alpha,\mu} \tau S_{t,\alpha,\mu}^\dagger$ with all operators $T_{t,\alpha,\mu}, S_{t,\alpha,\mu}$ supported in $S_\alpha$, e.g.\ via the matrix-unit expansion on $S_\alpha$), and $\operatorname*{ess\,sup}_{t \ge 0} \sum_{\alpha,\mu} \|T_{t,\alpha,\mu}\|\,\|S_{t,\alpha,\mu}\| \le K_0 n^{\alpha_0}$,
\end{enumerate}
the bare encoding followed by evolution up to time $t$ and fixed unperturbed minimum-weight decoding obeys
\begin{equation}\label{eq:main-diamond}
    \bigl\| \mathcal{D} \circ \mathcal{E}_{0 \to t} \circ \mathcal{E}_{\mathrm{enc}} - \mathrm{id}_{\mathcal{B}(\mathcal{H}_{\mathrm{log}})} \bigr\|_\diamond \le \exp(-c n) \qquad \text{for all } 0 \le t \le \exp(c n).
\end{equation}
Furthermore, for any noisy preparation channel $\mathcal{F}$ whose output states are supported in $\operatorname{ran}(P_{\lambda/2})$, one has $\|\mathcal{D} \circ \mathcal{E}_{0\to t} \circ \mathcal{F} - \mathcal{D} \circ \mathcal{F}\|_\diamond \le \exp(-c n)$ for all $0 \le t \le \exp(cn)$; in particular,~\eqref{eq:main-diamond} persists verbatim for $\mathcal{F} = \mathcal{N} \circ \mathcal{E}_{\mathrm{enc}}$ whenever the Kraus operators of the pre-storage noise channel $\mathcal{N}$ lie in the linear span of Pauli strings of weight at most $\lfloor n \min\{\lambda/(2\Delta),\, d_0/3\} \rfloor$.
\end{theorem}

When $H = H_0 + V$ is noncommuting, exact stationarity of $\sigma_\beta(H)$ is a strong requirement on generators that have strictly bounded support, and we do not construct a nontrivial dissipative generator inside the class of Theorem~\ref{thm:main-local} if $[H_0, V] \neq 0$. Physical quantum Gibbs samplers filter Heisenberg-evolved jump operators $S(u) = e^{iuH} S e^{-iuH}$ in time; when $H$ is geometrically local, those operators are quasi-local by Lieb--Robinson bounds~\cite{CKG25}. In Theorem~\ref{thm:main-filtered} we extend our storage estimate, under the same global bound $\|V\| \le \varepsilon n$, to this Heisenberg-filtered class. Our proof covers the Gaussian and shifted-Metropolis CKG samplers~\cite{CKG25} and closed-system unitary evolution at $T = 0$.

\begin{theorem}[Heisenberg-filtered quantum Gibbs samplers and zero-temperature unitary storage]\label{thm:main-filtered}
Assume \textup{(Q1)--(Q3)} with constants $w, \Delta, R_0, d_0, s > 0$, fix integers $r, r_A \ge 1$ and polynomial rate constants $K_0, \alpha_0, c_0 > 0$, and set $r_* = \max(r, r_A)$, $B = \max(1, r_* \Delta)$, $h = s d_0/5$, $\lambda = h/16$, $\eta = (\lambda \log 2)/(2B)$, $\kappa_0 = \min\{\eta, \log 2\}$, $c = \kappa_0 / 8$, $\varepsilon_0 = \lambda/4$, and $\beta_0 = 2\log 2/\lambda$. Then for every perturbation $V$ as in~\eqref{eq:perturbed-H} with $\|V\| \le \varepsilon n$ and $\varepsilon \le \varepsilon_0$:
\begin{enumerate}
    \item[\textup{(a)}] \emph{Abstract filtered generators:} For every $\beta \ge \beta_0$, every time-dependent Gibbs-preserving CPTP evolution whose generator lies in the bounded-first-moment Heisenberg-filtered class of Proposition~\ref{prop:abstract} (with support bound $r_*$ and $\operatorname*{ess\,sup}_{t \ge 0} \mathsf{M}_t \le K_0 n^{\alpha_0}$), and all $n \ge n_1(d_0, s, r_*, \Delta, K_0, \alpha_0)$, the diamond-norm bound~\eqref{eq:main-diamond}---as well as its noisy-preparation counterpart for channels $\mathcal{F}$ whose outputs are supported in $\operatorname{ran}(P_{\lambda/2})$---holds for all $0 \le t \le \exp(cn)$.
    \item[\textup{(b)}] \emph{Exact CKG quantum Gibbs samplers:} Fix $\beta \ge \beta_0$. Let $\{A^a\}_{a \in \mathcal{A}}$ be any finite family of jump operators of support at most $r_A$, invariant under taking adjoints with multiplicities, satisfying $\sum_{a \in \mathcal{A}} \|A^a\|^2 \le 1$ (such as normalized single-site Paulis $\sigma_x^\alpha/\sqrt{3n}$), and let $\kappa \in (0, n^{c_0}]$. Then there exists $n_2 = n_2(d_0, s, r_*, \Delta, \beta, c_0) < \infty$ such that for all $n \ge n_2$, both the Gaussian CKG Lindbladian $\kappa \mathcal{L}_\beta^{\mathrm{G}}$ and the shifted-Metropolis CKG Lindbladian $\kappa \mathcal{L}_\beta^{\mathrm{M}}$ of~\cite[Theorem~I.1, Eqs.~(1.1)--(1.5), (1.8), (2.5)]{CKG25} built from $H = H_0 + V$ obey~\eqref{eq:main-diamond} (and the $\operatorname{ran}(P_{\lambda/2})$ noisy-preparation bound) for all $0 \le t \le \exp(cn)$ (with the decay exponent $c = \kappa_0 / 8$ independent of $\beta$ and $c_0$).
    \item[\textup{(c)}] \emph{Zero-temperature closed-system unitary storage:} For purely unitary evolution $\mathcal{U}_t(\rho) = e^{-itH} \rho e^{itH}$ (requiring no temperature or Gibbs-state assumption) and any preparation channel $\mathcal{F}$ whose outputs are supported in $\operatorname{ran}(P_{\lambda/2})$, one has for all $n \ge n_{\mathrm{loc}}$ (defined in~\eqref{eq:core-size}) and all $|t| \le \exp(\eta n / 2)$,
    \[
        \bigl\| \mathcal{D} \circ \mathcal{U}_t \circ \mathcal{F} - \mathcal{D} \circ \mathcal{F} \bigr\|_\diamond \le (4 + 2\varepsilon n)\,\exp(-\eta n / 2);
    \]
    in particular $\|\mathcal{D} \circ \mathcal{U}_t \circ \mathcal{E}_{\mathrm{enc}} - \mathrm{id}_{\mathcal{B}(\mathcal{H}_{\mathrm{log}})}\|_\diamond \le (4 + 2\varepsilon n)\exp(-\eta n/2)$.
\end{enumerate}
\end{theorem}

The noisy-preparation estimates in Theorem~\ref{thm:main-filtered} apply to $\mathcal{F} = \mathcal{N} \circ \mathcal{E}_{\mathrm{enc}}$ whenever the Kraus operators of $\mathcal{N}$ lie in the linear span of Pauli strings whose weight is at most $\lfloor n \min\{\lambda/(2\Delta),\, d_0/3\} \rfloor$. At the end of the proof of Theorem~\ref{thm:main-local} we check that every output of such $\mathcal{F}$ is supported in $\operatorname{ran}(P_{\lambda/2})$ and that $\mathcal{D} \circ \mathcal{F} = \mathrm{id}$.

For any evolution $\{\mathcal{E}_{0 \to t}\}_{t \ge 0}$ whose stationary state is $\sigma_\beta$, we define the worst-case trace-norm and diamond-norm mixing times at accuracy $\epsilon > 0$ relative to the Gibbs replacement channel $\mathcal{R}_{\sigma_\beta}(\rho) := \operatorname{Tr}(\rho)\,\sigma_\beta$ by
\begin{align*}
    t_{\mathrm{mix}}^{\mathrm{Tr}}(\epsilon) &:= \inf\Bigl\{ t \ge 0 : \sup_{\rho} \tfrac{1}{2}\bigl\|\mathcal{E}_{0 \to t}(\rho) - \sigma_\beta\bigr\|_1 \le \epsilon \Bigr\}, \\
    t_{\mathrm{mix}}^{\diamond}(\epsilon) &:= \inf\Bigl\{ t \ge 0 : \tfrac{1}{2}\bigl\|\mathcal{E}_{0 \to t} - \mathcal{R}_{\sigma_\beta}\bigr\|_\diamond \le \epsilon \Bigr\},
\end{align*}
where we set $\inf \emptyset := \infty$. If $\mathcal{L}$ is a time-independent Lindbladian that obeys KMS detailed balance with respect to $\sigma_\beta$, then the operator $-\mathcal{L}^\dagger \ge 0$ is self-adjoint for the inner product $\langle A, B \rangle_{\sigma_\beta} = \operatorname{Tr}(\sigma_\beta^{1/2} A^\dagger \sigma_\beta^{1/2} B)$. We define its KMS spectral gap as the Rayleigh infimum
\[
    \mathrm{gap}_{\mathrm{KMS}}(\mathcal{L}) := \inf\Bigl\{ \frac{\langle A, -\mathcal{L}^\dagger(A) \rangle_{\sigma_\beta}}{\langle A, A \rangle_{\sigma_\beta}} : A \neq 0,\ \operatorname{Tr}(\sigma_\beta A) = 0 \Bigr\},
\]
which is $0$ whenever $\mathcal{L}^\dagger$ admits a non-scalar stationary observable.

If we instantiate Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered} with the explicit asymptotically good binary CSS qLTC families of~\cite{CHLT26,GGJ26}, then we get unconditional constant-rate passive quantum memories, exponential lower bounds on the mixing time, and KMS spectral-gap collapse.

\begin{theorem}[Explicit instantiation, mixing-time lower bound, and spectral-gap collapse]\label{thm:instantiation}
Fix integers $r, r_{\mathrm{dyn}}, r_A \ge 1$ and polynomial rate constants $K_0, \alpha_0, c_0 > 0$. There exist explicit, polynomial-time computable families of bounded-degree binary CSS stabilizer Hamiltonians $\{H_0^{(n)}\}$ on $n \to \infty$ qubits with $k = \Theta(n)$ logical qubits and uniform constants $T_0, \varepsilon_0, c > 0$ (determined by the code family and $r_* = \max(r, r_{\mathrm{dyn}}, r_A)$) such that for every $(T, \varepsilon) \in [0, T_0] \times [0, \varepsilon_0]$ and every $r$-body perturbation $V$ with $\|V\| \le \varepsilon n$:
\begin{enumerate}
    \item[\textup{(i)}] \emph{Constant-rate robust passive storage:} Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered} apply to $H = H_0^{(n)} + V$ with the common exponent $c$ (with $T = 0$ given by Theorem~\ref{thm:main-filtered}\textup{(c)}).
    \item[\textup{(ii)}] \emph{Exponential mixing-time lower bound:} For every fixed $T \in (0, T_0]$, every $\epsilon \in (0, 1/2)$, and every evolution $\{\mathcal{E}_{0 \to t}\}_{t \ge 0}$ satisfying the hypotheses of Theorem~\ref{thm:main-local} or Theorem~\ref{thm:main-filtered}\textup{(a)--(b)} at inverse temperature $\beta = T^{-1}$,
    \[
        t_{\mathrm{mix}}^{\diamond}(\epsilon) \ge t_{\mathrm{mix}}^{\mathrm{Tr}}(\epsilon) \ge \exp(c n)
    \]
    for all sufficiently large $n$; indeed, all $2^k$ computational-basis bare codewords remain pairwise separated at trace distance at least $1 - \exp(-cn)$ for all $0 \le t \le \exp(cn)$.
    \item[\textup{(iii)}] \emph{Exponentially small KMS spectral gap:} For every fixed $T \in (0, T_0]$ and every time-independent Lindbladian $\mathcal{L}$ belonging to the local or filtered/CKG classes of part~\textup{(ii)} that satisfies KMS detailed balance with respect to $\sigma_\beta(H)$ (in particular, the Gaussian and shifted-Metropolis CKG generators $\kappa\mathcal{L}_\beta^{\mathrm{G}}$ and $\kappa\mathcal{L}_\beta^{\mathrm{M}}$),
    \[
        \mathrm{gap}_{\mathrm{KMS}}(\mathcal{L}) \le \exp(-c'' n)
    \]
    for every $0 < c'' < c$ and all sufficiently large $n$.
\end{enumerate}
\end{theorem}

In our proof, global qLTC soundness and the CSS structure enter only when we check the local commutator property of the minimum-weight CSS decoder. If we decode instead with the fixed unperturbed reachability-component decoder $\mathcal{D}_{\mathrm{reach}}$ of Definition~\ref{def:reach-decoder}, then a linear Pauli energy barrier $E_{\mathrm{bar}} \ge b n$ is already enough.

\begin{theorem}[Generalization to arbitrary stabilizer codes with a linear Pauli energy barrier]\label{thm:main-barrier}
Let $\{H_0^{(n)}\}$ be any family of Pauli stabilizer Hamiltonians $H_0 = \sum_{a=1}^m \frac{I - C_a}{2}$ (not necessarily CSS or sound) with $k \ge 1$ logical qubits, nontrivial checks ($C_a \neq \pm I$) of weight at most $w$, combined qubit incidence at most $\Delta$, and a linear Pauli energy barrier $E_{\mathrm{bar}} \ge b n$ (Equation~\eqref{eq:pauli-barrier}) for a constant $b > 0$ independent of $n$. Set $h = b/2$, $\lambda = h/16 = b/32$, $\varepsilon_0 = \lambda/4$, $\beta_0 = 2\log 2/\lambda$, and replace $n_{\mathrm{loc}}$ by $n_{\mathrm{loc}}^{\mathrm{bar}} := 1 + \lceil\max\{4(r_*\Delta + 1)/b,\, B/\lambda\}\rceil$. Then Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered} hold with these parameters and with the fixed unperturbed reachability-component decoder $\mathcal{D}_{\mathrm{reach}}$ of Definition~\ref{def:reach-decoder} in place of $\mathcal{D}$ (with pre-storage Pauli-span recovery $\mathcal{D}_{\mathrm{reach}} \circ \mathcal{F} = \mathrm{id}$ for Pauli weights at most $\lfloor \lambda n/(2\Delta) \rfloor$). Moreover, for every fixed $T \in (0, \beta_0^{-1}]$, the exponential mixing-time lower bound and KMS spectral-gap collapse of Theorem~\ref{thm:instantiation}\textup{(ii)--(iii)} hold across $\varepsilon \in [0, \varepsilon_0]$.
\end{theorem}

\subsection{Comparison with recent literature}\label{sec:lit-comparison}

In Table~\ref{tab:comparison} we compare the scope of Theorems~\ref{thm:main-local}--\ref{thm:main-barrier} with prior and recent work. Rakovszky, Placke, Breuckmann, and Khemani~\cite[Theorem~S\,III.4 and Example~S\,III.2]{RPBK26} use a bottleneck theorem to prove exponential mixing-time lower bounds for weakly perturbed commuting-projector models that have extensive energy barriers under $\|V\| \le g n$. Their class includes good expanding CSS codes, which we cover in Theorem~\ref{thm:main-barrier} via linear confinement, and in their proof they use a single-eigenstate window bound~\cite[Lemma~S\,III.3]{RPBK26} that parallels our two-sided subspace Lemma~\ref{lem:windows}. Their sufficient threshold $g^*(\beta) = (\kappa/4)e^{-\Omega(\beta)}$ in~\cite[Eq.~(S70)]{RPBK26} vanishes exponentially as $T \to 0$, and they prove a bottleneck mixing bound rather than decoder-based state recovery.

Three recent papers based on spacetime cluster expansions study thermal and perturbative stability together. First, Liu, Ma, and Fang~\cite{LMF26} use linked-cluster expansions to show that locally erasable codes such as the four-dimensional toric code are self-correcting under weak local perturbations, with a threshold that is uniform down to $T = 0$ and a diamond-norm bound for decoding a thermal encoding under time-dependent Gibbs-preserving local dynamics, including the Gaussian CKG sampler~\cite[Proposition~S5 and Section~S6.5]{LMF26}. Since their global grouping meets a counting obstruction at extensive rate~\cite[Section~S12.3]{LMF26}, their bound covers $k = O(1)$ logical qubits. Second, De~Roeck, Lucas, and Vandenbosch~\cite{DRLV26} prove thermal topological order and closed-system expectation stability of dressed logicals with a $\beta$-uniform threshold (at fixed $\beta$ for large $n$) for sound codes with metachecks, which they illustrate on graph products and the four-dimensional toric code ($k = o(n)$ examples) with a perturbation-independent decoder.

Third, Yin, Li, Khemani, and Rakovszky~\cite[Theorems~6.7, 7.2, 7.3 and Section~6.4]{YLKR26} prove thermal phase stability with a $\beta$-uniform threshold (for $\beta_c \le \beta \le n^{c_\beta}$) and sub-exponential mixing lower bounds from conditioned Gibbs states for codes that admit local syndrome removal. Their class includes constant-rate four-dimensional hypergraph-product codes with $D_s, D_c = \Omega(n^{1/4})$ and $D_0 = \Omega(n^{1/2})$, though verification on qLTCs is left open. On the $T = 0$ axis, Lucas~\cite[Theorem~3.3]{Luc26} proves approximate conservation of dressed logical operators under local-strength perturbed unitary dynamics at finite energy density for linear-confinement qLDPC codes on a low-energy subspace; his lifetime is exponential in the confinement length, which is $\exp(\Omega(n))$ when the confinement range is linear in $n$.

Our results complement these papers since we prove exponential-in-$n$ lifetimes and full-register diamond-norm error $e^{-cn}$ from bare or $P_{\lambda/2}$-noisy inputs under a fixed unperturbed decoder, for constant-rate good qLTCs and arbitrary linear-barrier stabilizer codes, where $\varepsilon_0$ is independent of temperature down to $T = 0$. Earlier cluster-expansion work gave $\beta$-uniform thresholds for decoded or dressed storage with $k = O(1)$ or $o(n)$ logical qubits~\cite{DRLV26,LMF26}, and for thermal phase stability with sub-exponential mixing bounds in constant-rate four-dimensional hypergraph-product codes~\cite[Theorem~6.7 and Section~6.4]{YLKR26}. In our theorems we get a $\beta$-uniform threshold for good qLTCs where we have decoded full-register storage and exponential lifetimes, and we cover the Gaussian and shifted-Metropolis CKG samplers under $\|V\| \le \varepsilon n$ with no cluster expansion.

\section{Syndromes and a Fixed Decoder}\label{sec:syndrome}

\subsection{From normalized tests to check energy}

Up to phase, we write $X(x)Z(z)$ for the Pauli string that corresponds to binary vectors $x, z \in \mathbb{F}_2^n$. Its syndrome is
\[
    j = (j_Z, j_X) = (H_Z x, H_X z),
\]
where a coordinate is $1$ when the corresponding check anticommutes with $X(x)Z(z)$. If we act on $\mathcal{C}$ with $X(x)Z(z)$, then any codeword lands in the simultaneous check eigenspace whose energy is $|j| = |j_Z| + |j_X|$. In that sum we count every listed check, allowing linear dependencies and repetitions, and by (Q1) every qubit belongs to $\le \Delta$ checks across $H_X$ and $H_Z$.

\begin{proposition}[Normalization of soundness]\label{prop:qltc-soundness}
Assume \textup{(Q1)--(Q2)} and $d \ge 2$, with no zero rows in $H_X$ or $H_Z$. Then
\[
    \min(m_X, m_Z) \ge \frac{R_0 n}{w}, \qquad m_X + m_Z \le \Delta n.
\]
If each matrix $M \in \{H_X, H_Z\}$ with $m_M$ rows satisfies
\begin{equation}\label{eq:normalized-checks}
    \frac{|M u|}{m_M} \ge \rho\,\frac{\mathrm{dist}(u, \ker M)}{n} \qquad (u \in \mathbb{F}_2^n),
\end{equation}
then \textup{(Q3)} holds with $s = \rho R_0 / w$. More generally, one may take $s = \rho c_m$ when $\min(m_X, m_Z) \ge c_m n$.
\end{proposition}

\begin{proof}
Suppose $i$ is a qubit that lies outside the union of the supports of all $X$-checks. The single-site operator $Z_i$ commutes with every check, and since $d \ge 2$, $Z_i$ is not a nontrivial logical operator, so $\pm Z_i$ lies in the stabilizer group $\mathcal{S}$. If there are $l$ such qubits, then those $l$ single-site operators generate an elementary abelian $2$-subgroup of $\mathcal{S}$ whose order is $2^l$, which gives us $\dim\mathcal{C} = 2^n / |\mathcal{S}| \le 2^{n-l}$ and $n - l \ge k$. Hence at least $k$ qubits lie in the union of the $X$-check supports, so we have $w m_X \ge k \ge R_0 n$. If we swap $X$ and $Z$, then we also have $w m_Z \ge R_0 n$. Since every row has weight at least $1$, we count qubit--check incidences in two ways and get $m_X + m_Z \le \Delta n$. If we drop any zero row before we do this count, then $H_0$ and the kernels are unchanged, and the left-hand side of~\eqref{eq:normalized-checks} does not decrease.

Equation~\eqref{eq:normalized-checks} is the normalization that appears in~\cite[Definitions~2.4 and~2.6]{DLV24} and~\cite[Definition~2.1]{CHLT26}. Given any feasible syndrome $j = (j_Z, j_X)$, we choose minimum-Hamming-weight solutions $x, z \in \mathbb{F}_2^n$ of $H_Z x = j_Z$ and $H_X z = j_X$. Since their weights equal the distances of any solutions to $\ker H_Z$ and $\ker H_X$, the string $X(x)Z(z)$ has syndrome $j$ and its weight is at most
\[
    |x| + |z| \le \frac{n}{\rho}\!\left(\frac{|j_Z|}{m_Z} + \frac{|j_X|}{m_X}\right) \le \frac{|j|}{\rho c_m}.
\]
Any minimum-weight Pauli $E_j$ whose syndrome is $j$ has weight at most $|x| + |z|$, so we get (Q3).
\end{proof}

\subsection{A tensor decomposition on the entire physical space}

We let $\mathcal{J} = \operatorname{im} H_Z \times \operatorname{im} H_X$ be the set of feasible syndromes. For every $j \in \mathcal{J}$ we fix once and for all a Hermitian minimum-weight Pauli $E_j$ that realizes $j$, with $E_0 = I$. We let $W : \mathcal{H}_{\mathrm{log}} \to \mathcal{H}_{\mathrm{phys}}$ be the bare encoding isometry whose range is $\mathcal{C}$, so that $\mathcal{E}_{\mathrm{enc}}(\tau) = W \tau W^\dagger$. Putting $\mathcal{H}_{\mathrm{syn}} = \mathbb{C}^{\mathcal{J}}$, we define
\begin{equation}\label{eq:syn-coordinates}
    U : \mathcal{H}_{\mathrm{syn}} \otimes \mathcal{H}_{\mathrm{log}} \longrightarrow \mathcal{H}_{\mathrm{phys}},
    \qquad U(|j\rangle \otimes v) = E_j W v.
\end{equation}
Since distinct syndromes have opposite eigenvalues on at least one check, $U$ is an isometry. Since $|\mathcal{J}| = 2^{\operatorname{rank} H_X + \operatorname{rank} H_Z} = 2^{n-k}$ is the order of the stabilizer group, we have $\dim(\mathcal{H}_{\mathrm{syn}} \otimes \mathcal{H}_{\mathrm{log}}) = 2^n$, hence $U$ is unitary. In these coordinates we have
\[
    U^\dagger H_0 U = \sum_{j \in \mathcal{J}} |j|\,|j\rangle\langle j| \otimes I_{\mathrm{log}}.
\]

In these coordinates we also see why the all-state operator convention of~\cite[Definition~3.1 and Eqs.~(3.1)--(3.3)]{GGJ26} implies (Q3). By~\eqref{eq:syn-coordinates}, any Pauli that has syndrome $j$ maps $\mathcal{C}$ onto the full sector $E_j \mathcal{C}$, so the span of weight-$\le a$ Pauli translates of $\mathcal{C}$ is the direct sum of sectors where $\mathrm{wt}(E_j) \le a$. The quantum Hamming-distance operator $D_{\mathcal{Q}}$ of~\cite[Eq.~(3.2)]{GGJ26} is therefore multiplication by $\mathrm{wt}(E_j)$ on sector $j$. If we test $H_0 / m \succeq (\sigma / n) D_{\mathcal{Q}}$ on sector $j$, then we get $|j| \ge (\sigma m / n)\,\mathrm{wt}(E_j)$, which gives (Q3) with $s = \sigma m / n$ (or any uniform positive lower bound on it).

\begin{definition}[Minimum-weight syndrome decoder]\label{def:decoder}
Define the CPTP map $\mathcal{D} : \mathcal{B}(\mathcal{H}_{\mathrm{phys}}) \to \mathcal{B}(\mathcal{H}_{\mathrm{log}})$ by
\[
    \mathcal{D}(\tau) = \operatorname{Tr}_{\mathrm{syn}}(U^\dagger \tau U).
\]
Equivalently, $\mathcal{D}$ measures the syndrome $j$, applies $E_j$, and inverts $W$ on $\mathcal{C}$. It depends only on the unperturbed code and the fixed representatives $\{E_j\}$ (with no computational restriction imposed on choosing them).
\end{definition}

We fix a finite-dimensional reference Hilbert space $\mathcal{H}_R$ and a contraction $A \in \mathcal{B}(\mathcal{H}_{\mathrm{log}} \otimes \mathcal{H}_R)$ with $\|A\| \le 1$. When we identify $\mathcal{H}_{\mathrm{phys}}$ with $\mathcal{H}_{\mathrm{syn}} \otimes \mathcal{H}_{\mathrm{log}}$ via $U$, we write
\[
    D := (\mathcal{D}^\dagger \otimes \mathrm{id}_R)(A) = I_{\mathrm{syn}} \otimes A.
\]
We view all physical operators and spectral projections on $\mathcal{H}_{\mathrm{phys}} \otimes \mathcal{H}_R$ as acting by $I_R$ on $\mathcal{H}_R$, which gives us $\|D\| \le 1$ and $[H_0, D] = 0$.

\subsection{Local action on low syndromes}

We fix an integer $r_* \ge 1$ that covers the supports of all local operators we study ($r_* = \max(r, r_{\mathrm{dyn}})$ in Theorem~\ref{thm:main-local} and $r_* = \max(r, r_A)$ in Theorem~\ref{thm:main-filtered}). We let
\begin{equation}\label{eq:core-parameters}
    h = \frac{s d_0}{5}, \qquad
    \lambda = \frac{h}{16}, \qquad
    B = \max(1, r_* \Delta), \qquad
    \eta = \frac{\lambda \log 2}{2B},
\end{equation}
and we define the system-size cutoff
\begin{equation}\label{eq:core-size}
    n_{\mathrm{loc}} = 1 + \left\lceil \max\left\{ \frac{2}{d_0},\ \frac{10(r_* \Delta / s + r_*)}{d_0},\ \frac{B}{\lambda} \right\} \right\rceil.
\end{equation}

\begin{lemma}[Exact local commutator]\label{lem:local-commutator}
For every $n \ge 1$ and every physical operator $T \in \mathcal{B}(\mathcal{H}_{\mathrm{phys}})$ supported on at most $r_*$ qubits, $T$ has no matrix elements between $H_0$-eigenspaces whose energies differ by more than $B$. Moreover, for every $n \ge n_{\mathrm{loc}}$,
\[
    [D, T] P_h = 0.
\]
\end{lemma}

\begin{proof}
We expand $T$ as a linear combination of Pauli strings whose support lies in $\operatorname{supp}(T)$. Any Pauli string $F$ whose weight is at most $r_*$ anticommutes with at most $r_* \Delta \le B$ checks, so the $H_0$-bandwidth bound holds for all $n \ge 1$. Suppose now that $n \ge n_{\mathrm{loc}}$. If $F$ maps syndrome $j$ to $j'$ where $|j| \le h n$, then we have $|j'| \le |j| + r_* \Delta$. Since the Pauli string $E_{j'}^\dagger F E_j$ has zero syndrome, we apply (Q3) at $j$ and $j'$ (even if $|j'| > h n$) and use $n \ge n_{\mathrm{loc}}$ to bound its weight by
\[
    \mathrm{wt}(E_{j'}) + \mathrm{wt}(F) + \mathrm{wt}(E_j)
    \le \frac{2 h n + r_* \Delta}{s} + r_*
    = \frac{2}{5} d_0 n + \frac{r_* \Delta}{s} + r_*
    < \frac{d_0 n}{2} < d.
\]
Any zero-syndrome Pauli whose weight is strictly below $d$ lies in $\langle i\rangle \mathcal{S}$, so it acts as a scalar phase on $\mathcal{C}$. Therefore $F$ maps $U(|j\rangle \otimes v)$ to $\omega_{F,j} U(|j'\rangle \otimes v)$ for a phase $\omega_{F,j}$ that does not depend on $v \in \mathcal{H}_{\mathrm{log}}$, which means we have $D F = F D$ on all of $\operatorname{ran}(P_h) \otimes \mathcal{H}_R$. When we sum over $F$, we get $[D, T] P_h = 0$.
\end{proof}

By Lemma~\ref{lem:local-commutator} we have $[H, D] P_h = [V, D] P_h = 0$, so the commutator is zero on $P_h$ even when $V$ maps states slightly above energy $h n$.

\section{Dimension-Free Comparison of Energy Windows}\label{sec:windows}

Although $V$ has extensive operator norm $\|V\| \le \varepsilon n$, every term in $V$ acts on at most $r \le r_*$ qubits. Thus $V$ has $H_0$-bandwidth at most $B = O(1)$ and does not couple spectral subspaces across a macroscopic gap $\lambda n$ in one step. In Lemma~\ref{lem:rectangular} we prove a rectangular Sylvester bound, and in Lemma~\ref{lem:windows} we iterate it $\lceil \lambda n / (2B) \rceil$ times so that we get exponentially small overlaps in either direction with no Hilbert-space dimension factor.

\begin{lemma}[Rectangular Sylvester bound]\label{lem:rectangular}
Let $A_1, A_2$ be self-adjoint operators on finite-dimensional Hilbert spaces with $A_1 \ge u I$ and $A_2 \le v I$, where $u > v$. Then the unique solution $X$ to $A_1 X - X A_2 = Y$ satisfies $\|X\| \le \|Y\| / (u - v)$ in operator norm.
\end{lemma}

\begin{proof}
For $t \ge 0$ we compute $\frac{d}{dt}(e^{-t A_1} X e^{t A_2}) = -e^{-t A_1} Y e^{t A_2}$, and we have $\|e^{-t A_1} X e^{t A_2}\| \le e^{-t(u-v)} \|X\| \to 0$ as $t \to \infty$. If we integrate over $[0, \infty)$, then we find
\[
    X = \int_0^\infty e^{-t A_1} Y e^{t A_2}\,dt,
\]
whose operator norm is at most $\int_0^\infty e^{-t(u-v)} \|Y\|\,dt = \|Y\| / (u - v)$. On the other hand, if we differentiate $e^{-t A_1} Y e^{t A_2}$ directly, then we see that this integral solves $A_1 X - X A_2 = Y$, so existence holds as well.
\end{proof}

\begin{lemma}[Spectral-window comparison]\label{lem:windows}
Assume $V$ is as in~\eqref{eq:perturbed-H} with $r \le r_*$ (so that $V$ has $H_0$-bandwidth at most $B$ by Lemma~\ref{lem:local-commutator}) and $\|V\| \le \varepsilon n$ with $\varepsilon \le \lambda / 4$. Then for all $n \ge 1$ and all real $a, b$ with $b - a \ge \lambda$,
\begin{equation}\label{eq:windows}
    \max\bigl\{ \|(I - P_b) Q_a\|,\ \|(I - Q_b) P_a\| \bigr\} \le e^{-\eta n},
\end{equation}
and hence $\|(I - P_b) Q_a\| + \|(I - Q_b) P_a\| \le 2 e^{-\eta n}$. The estimate is unchanged upon tensoring with $I_R$ for any reference space $\mathcal{H}_R$.
\end{lemma}

\begin{proof}
By the Pauli incidence count in Lemma~\ref{lem:local-commutator}, which holds for all $n \ge 1$, the perturbation $V$ has $H_0$-bandwidth at most $B$. For any $b > a$ we restrict $H_0$ to $\operatorname{ran}(I - P_b)$, where $H_0 > b n$, and $H$ to $\operatorname{ran}(Q_a)$, where $H \le a n$, so that
\[
    H_0 (I - P_b) Q_a - (I - P_b) Q_a H = -(I - P_b) V Q_a.
\]
Since $(I - P_b) V P_{b - B/n} = 0$, we have $(I - P_b) V Q_a = (I - P_b) V (I - P_{b - B/n}) Q_a$. If we apply Lemma~\ref{lem:rectangular} with $u = b n$ and $v = a n$ (the left-hand side is trivially $0$ if either spectral subspace is zero), then we obtain
\begin{equation}\label{eq:window-step-a}
    \|(I - P_b) Q_a\| \le \frac{\|V\|}{(b - a)n} \|(I - P_{b - B/n}) Q_a\| \le \frac{\varepsilon}{b - a} \|(I - P_{b - B/n}) Q_a\|.
\end{equation}
If we reverse the roles of $H$ and $H_0$, then we get $H(I - Q_b) P_a - (I - Q_b) P_a H_0 = (I - Q_b) V P_a$. Since $V P_a = P_{a + B/n} V P_a$, we have $(I - Q_b) V P_a = (I - Q_b) P_{a + B/n} V P_a$, and by Lemma~\ref{lem:rectangular} we find
\begin{equation}\label{eq:window-step-b}
    \|(I - Q_b) P_a\| \le \frac{\varepsilon}{b - a} \|(I - Q_b) P_{a + B/n}\|.
\end{equation}
Whenever $b - a \ge \lambda$, we iterate~\eqref{eq:window-step-a} and~\eqref{eq:window-step-b} $M = \lceil \lambda n / (2B) \rceil$ times. Before step $j + 1$ ($0 \le j < M$), the remaining separation is $b - a - j B/n \ge \lambda - (M - 1) B/n > \lambda / 2$, so every factor is at most $\varepsilon / (\lambda / 2) \le 1/2$. Since the final product of spectral projections has norm at most $1$, we have $2^{-M} \le 2^{-\lambda n / (2B)} = e^{-\eta n}$ for both overlaps, and when we tensor with $I_R$ the operator norm is unchanged.
\end{proof}

\section{Thermal Confinement and Local Markovian Storage}\label{sec:local}

\subsection{Time-uniform energy confinement}

If we want a perturbation threshold $\varepsilon_0$ that does not depend on inverse temperature $\beta$, we do not dominate an unperturbed low-energy state directly by $e^{-\beta H}$ across a spectral tail. We instead compress the physical marginal onto the perturbed low-energy window $Q' = Q_{3\lambda/2}$ at trace-norm cost $2e^{-\eta n}$ by Lemma~\ref{lem:windows}, and we then dominate the compressed operator by $e^{3\beta\lambda n/2} e^{-\beta H}$ (Figure~\ref{fig:energy-windows}).

We write $\rho_t = (\mathcal{E}_{0 \to t} \otimes \mathrm{id}_R)(\rho_0)$ and let $\bar\rho_t = \operatorname{Tr}_R(\rho_t)$ be its physical marginal. We also set
\[
    Q := Q_{5\lambda/2}, \qquad \kappa_0 := \min\{\eta, \log 2\}, \qquad c := \frac{\kappa_0}{8}.
\]

\begin{proposition}[Time-uniform energy confinement]\label{prop:confinement}
Let $\rho_0$ be any joint density operator on $\mathcal{H}_{\mathrm{phys}} \otimes \mathcal{H}_R$ supported in $\operatorname{ran}(P_{\lambda/2} \otimes I_R)$. If the CPTP map $\mathcal{E}_{0 \to t}$ preserves $\sigma_\beta$ for $\beta \ge \beta_0 = 2\log(2)/\lambda$ and $\varepsilon \le \lambda/4$, then
\begin{equation}\label{eq:confined}
    \operatorname{Tr}\bigl((I - Q)\rho_t\bigr)
    \le 2 e^{-\eta n} + e^{(\log 2 - \beta\lambda) n}
    \le 3 e^{-\kappa_0 n}.
\end{equation}
\end{proposition}

\begin{proof}
We let $P = P_{\lambda/2}$, $Q' = Q_{3\lambda/2}$, and $\sigma_0 = Q' \bar\rho_0 Q'$. Since $\bar\rho_0 = P \bar\rho_0 P$ and $\|\bar\rho_0\|_1 = 1$, we write $\bar\rho_0 - \sigma_0 = (I - Q') P \bar\rho_0 + Q' \bar\rho_0 P (I - Q')$ and apply Lemma~\ref{lem:windows} with gap $3\lambda/2 - \lambda/2 = \lambda$ to find
\[
    \|\bar\rho_0 - \sigma_0\|_1 \le 2 \|(I - Q') P\| \le 2 e^{-\eta n}.
\]
Since $0 \le \bar\rho_0 \le I$, spectral calculus on $H$ gives
\[
    0 \le \sigma_0 \le Q' \le e^{3\beta\lambda n / 2} e^{-\beta H}.
\]
Since $\mathcal{E}_{0 \to t}$ is positive and fixes $e^{-\beta H}$ (as it fixes $\sigma_\beta$), we have $0 \le \mathcal{E}_{0 \to t}(\sigma_0) \le e^{3\beta\lambda n / 2} e^{-\beta H}$. By trace-norm contractivity of $\mathcal{E}_{0 \to t}$ on Hermitian operators and $0 \le I - Q \le I$, we deduce
\begin{align*}
    \operatorname{Tr}\bigl((I - Q)\rho_t\bigr)
    &= \operatorname{Tr}\bigl((I - Q)\bar\rho_t\bigr) \\
    &\le \|\mathcal{E}_{0\to t}(\bar\rho_0 - \sigma_0)\|_1 + \operatorname{Tr}\bigl((I - Q)\mathcal{E}_{0\to t}(\sigma_0)\bigr) \\
    &\le 2 e^{-\eta n} + e^{3\beta\lambda n / 2} \operatorname{Tr}\bigl((I - Q_{5\lambda/2}) e^{-\beta H}\bigr) \\
    &\le 2 e^{-\eta n} + 2^n e^{-\beta\lambda n}
    = 2 e^{-\eta n} + e^{(\log 2 - \beta\lambda) n}.
\end{align*}
Since $\beta \lambda \ge 2\log 2$, we have $\log 2 - \beta\lambda \le -\log 2 \le -\kappa_0$ and $-\eta \le -\kappa_0$, hence~\eqref{eq:confined} follows. The physical dimension $2^n$ enters the trace with no dependence on $R$, and since we compress onto $Q'$ before Gibbs domination, our threshold $\varepsilon_0 = \lambda/4$ is independent of $\beta$. In our argument we use positivity, trace preservation, and invariance of $\sigma_\beta$, and complete positivity is not needed.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=0.95\textwidth]{fig2_energy_windows.pdf}
\caption{Spectral-window hierarchy on $E/n$ in units of $\lambda = h/16$. (a)~In Proposition~\ref{prop:confinement}, we compress $\bar\rho_0$ from $P_{\lambda/2}$ onto $Q' = Q_{3\lambda/2}$ across a Sylvester gap $\lambda$ at trace-norm cost $2e^{-\eta n}$, then dominate the compressed operator by $e^{3\beta\lambda n/2} e^{-\beta H}$ across the Gibbs margin $\lambda$ to bound $\operatorname{Tr}((I-Q_{5\lambda/2})\rho_t) \le 2e^{-\eta n} + e^{-(\beta\lambda - \log 2)n}$ in~\eqref{eq:confined}. (b)~A separation $27\lambda/2$ isolates $Q_{5\lambda/2}$ from $I - P_h$; the $M$-step Sylvester bound suppresses $\|(I - P_h)Q_{5\lambda/2}\| \le e^{-\eta n}$, and the index ranges $j \le 12$ and $k \le 15$ of Lemma~\ref{lem:evolved} (including $Q_{11\lambda/2}$ in Proposition~\ref{prop:diss}) fit inside this separation.}\label{fig:energy-windows}
\end{figure}

\subsection{Transfer from commutator bounds to diamond-norm storage}

Given an absolutely continuous CPTP evolution $\{\mathcal{E}_{0 \to t}\}_{t \ge 0}$ whose generator is $\mathcal{L}_t$, we set $M_t := (\mathcal{L}_t^\dagger \otimes \mathrm{id}_R)(D)$. We let $\mathcal{L}_t^\dagger$ be the bilinear trace-pairing dual that obeys $\operatorname{Tr}(X \mathcal{L}_t(\tau)) = \operatorname{Tr}(\mathcal{L}_t^\dagger(X) \tau)$, which is also the Hilbert--Schmidt adjoint since $\mathcal{L}_t$ preserves Hermiticity. If $\mathcal{L}_t(\sigma_\beta) = 0$ for almost every $t \ge 0$ and the generator is essentially bounded (as in Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered}), then $\sigma_\beta$ is the unique solution of the linear ODE from $\sigma_\beta$, so we have $\mathcal{E}_{0 \to t}(\sigma_\beta) = \sigma_\beta$ for all $t \ge 0$.

\begin{lemma}[Transfer to diamond-norm storage]\label{lem:transfer}
Under the hypotheses of Proposition~\ref{prop:confinement} for all $t \ge 0$, suppose that uniformly over all finite-dimensional reference spaces $\mathcal{H}_R$, all contractions $A \in \mathcal{B}(\mathcal{H}_{\mathrm{log}} \otimes \mathcal{H}_R)$, and almost every $t \ge 0$,
\[
    \|M_t\| \le p(n), \qquad \|M_t Q\| \le p(n)\,e^{-\kappa_0 n / 2}
\]
for a function $p(n) > 0$. Then for every $n$ large enough that $(1 + \sqrt{3})\,p(n) \le e^{\kappa_0 n / 4}$ and every $0 \le t \le e^{c n}$,
\begin{equation}\label{eq:decoded-states}
    \bigl\| (\mathcal{D} \otimes \mathrm{id}_R)(\rho_t - \rho_0) \bigr\|_1 \le e^{-c n}.
\end{equation}
Consequently, for every preparation channel $\mathcal{F}$ whose output states are supported in $\operatorname{ran}(P_{\lambda/2})$,
\begin{equation}\label{eq:decoded-diamond}
    \bigl\| \mathcal{D} \circ \mathcal{E}_{0 \to t} \circ \mathcal{F} - \mathcal{D} \circ \mathcal{F} \bigr\|_\diamond \le e^{-c n} \qquad (0 \le t \le e^{c n}).
\end{equation}
\end{lemma}

\begin{proof}
At almost every $t \ge 0$ we split the time derivative as
\[
    \frac{d}{dt}\operatorname{Tr}(D \rho_t) = \operatorname{Tr}(M_t \rho_t) = \operatorname{Tr}(M_t Q \rho_t) + \operatorname{Tr}\bigl(M_t (I - Q) \rho_t\bigr).
\]
The first term has magnitude at most $\|M_t Q\| \le p(n) e^{-\kappa_0 n / 2}$. For the second term we apply Hilbert--Schmidt Cauchy--Schwarz and Proposition~\ref{prop:confinement} to get
\[
    \bigl|\operatorname{Tr}\bigl(M_t (I - Q) \rho_t\bigr)\bigr|
    = \bigl|\operatorname{Tr}\bigl((\rho_t^{1/2} M_t)((I - Q)\rho_t^{1/2})\bigr)\bigr|
    \le \|M_t\| \sqrt{\operatorname{Tr}\bigl((I - Q)\rho_t\bigr)}
    \le \sqrt{3}\,p(n)\,e^{-\kappa_0 n / 2}.
\]
Thus $|\frac{d}{dt}\operatorname{Tr}(D \rho_t)| \le (1 + \sqrt{3}) p(n) e^{-\kappa_0 n / 2} \le e^{-\kappa_0 n / 4}$. If we integrate over $[0, t]$ for $0 \le t \le e^{c n}$ (where $c = \kappa_0 / 8$), then we have
\[
    \bigl|\operatorname{Tr}\bigl(A\,(\mathcal{D} \otimes \mathrm{id}_R)(\rho_t - \rho_0)\bigr)\bigr|
    = \bigl|\operatorname{Tr}(D(\rho_t - \rho_0))\bigr|
    \le e^{c n} e^{-\kappa_0 n / 4} = e^{-c n}.
\]
If we take the supremum over all contractions $A$, then~\eqref{eq:decoded-states} follows.

For~\eqref{eq:decoded-diamond}, we set $\Phi := \mathcal{D} \circ \mathcal{E}_{0 \to t} \circ \mathcal{F} - \mathcal{D} \circ \mathcal{F}$. For any state $\omega$ on $\mathcal{H}_{\mathrm{log}} \otimes \mathcal{H}_R$, the state $\rho_0 := (\mathcal{F} \otimes \mathrm{id}_R)(\omega)$ has physical marginal supported in $\operatorname{ran}(P_{\lambda/2})$, so $\rho_0$ is supported in $\operatorname{ran}(P_{\lambda/2} \otimes I_R)$ and we have $\|(\Phi \otimes \mathrm{id}_R)(\omega)\|_1 \le e^{-c n}$ by~\eqref{eq:decoded-states}. If $Y$ is any Hermitian operator with $\|Y\|_1 = 1$, then we split it into positive and negative parts $Y = Y_+ - Y_-$ with $\operatorname{Tr} Y_+ + \operatorname{Tr} Y_- = 1$ and deduce $\|(\Phi \otimes \mathrm{id}_R)(Y)\|_1 \le e^{-c n}$. Given any operator $X$ on $\mathcal{H}_{\mathrm{log}} \otimes \mathcal{H}_R$ with $\|X\|_1 = 1$, we adjoin a register $\mathbb{C}^2$ and form the Hermitian operator $Y = \frac{1}{2}\begin{pmatrix} 0 & X \\ X^\dagger & 0 \end{pmatrix}$ of trace norm $1$. Since $\Phi$ preserves Hermiticity, we have $\|(\Phi \otimes \mathrm{id}_{R \otimes \mathbb{C}^2})(Y)\|_1 = \|(\Phi \otimes \mathrm{id}_R)(X)\|_1 \le e^{-c n}$, and taking the supremum over $R$ and $X$ proves~\eqref{eq:decoded-diamond}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-local}]
For any local summand $\mathcal{L}_{t,\alpha}(\tau) = \sum_\mu T_\mu \tau S_\mu^\dagger$ (where we suppress $t, \alpha$), its trace-pairing dual acts as $\mathcal{L}_{t,\alpha}^\dagger(X) = \sum_\mu S_\mu^\dagger X T_\mu$. Trace annihilation $\operatorname{Tr}(\mathcal{L}_{t,\alpha}(\tau)) = 0$ for all $\tau$ implies $\sum_\mu S_\mu^\dagger T_\mu = 0$, so we write
\[
    (\mathcal{L}_{t,\alpha}^\dagger \otimes \mathrm{id}_R)(D)
    = \sum_\mu S_\mu^\dagger D T_\mu - \sum_\mu S_\mu^\dagger T_\mu D
    = \sum_\mu S_\mu^\dagger [D, T_\mu].
\]
By Lemma~\ref{lem:local-commutator}, every commutator $[D, T_\mu]$ annihilates $P_h$ on the right for all $n \ge n_{\mathrm{loc}}$, and the coherent term $i\gamma_{\mathrm{coh}}(t)[H, D] = i\gamma_{\mathrm{coh}}(t)[V, D]$ also annihilates $P_h$. Hence we have
\[
    M_t P_h = 0, \qquad
    \|M_t\| \le 2 K_0 n^{\alpha_0}(1 + \varepsilon n) \le 2 K_0 n^{\alpha_0}(1 + \varepsilon_0 n).
\]
Since $h - 5\lambda/2 = 27\lambda/2 \ge \lambda$, Lemma~\ref{lem:windows} gives
\[
    \|M_t Q\| = \|M_t (I - P_h) Q\| \le \|M_t\| e^{-\eta n} \le \|M_t\| e^{-\kappa_0 n / 2}.
\]
We apply Lemma~\ref{lem:transfer} with $p(n) = 2 K_0 n^{\alpha_0}(1 + \varepsilon_0 n)$ to get~\eqref{eq:decoded-diamond} for all $n \ge n_0$, where we pick $n_0 \ge n_{\mathrm{loc}}$ so that $(1 + \sqrt{3}) p(n) \le e^{\kappa_0 n / 4}$ for all $n \ge n_0$. For bare encodings we have $\mathcal{D} \circ \mathcal{E}_{\mathrm{enc}} = \mathrm{id}$, which proves~\eqref{eq:main-diamond}.

Finally, let $\mathcal{N}(\tau) = \sum_a K_a \tau K_a^\dagger$ be a pre-storage noise channel whose Kraus operators lie in the linear span of Pauli strings of weight at most $t_* := \lfloor n \min\{\lambda/(2\Delta),\, d_0/3\} \rfloor$, and set $\mathcal{F} = \mathcal{N} \circ \mathcal{E}_{\mathrm{enc}}$. Any such Pauli string $F$ flips at most $t_* \Delta \le \lambda n / 2$ checks, so every output of $\mathcal{F}$ is supported in $\operatorname{ran}(P_{\lambda/2})$. Its minimum-weight correction $E_{\sigma(F)}$ obeys $\mathrm{wt}(E_{\sigma(F)}^\dagger F) \le 2\mathrm{wt}(F) \le 2 d_0 n / 3 < d$, so we have $U^\dagger F W v = \omega_F |\sigma(F)\rangle \otimes v$ for a phase $\omega_F$ independent of $v \in \mathcal{H}_{\mathrm{log}}$. By linearity we get $U^\dagger K_a W v = |\phi_a\rangle \otimes v$ for a fixed vector $|\phi_a\rangle \in \mathcal{H}_{\mathrm{syn}}$ independent of $v$. Since $\sum_a K_a^\dagger K_a = I$, we have $\sum_a \|\phi_a\|^2 = 1$, and we conclude that $\mathcal{D} \circ \mathcal{F} = \mathrm{id}$ identically.
\end{proof}

\section{Heisenberg-Filtered Gibbs Samplers and Closed Dynamics}\label{sec:filtered}

Throughout this section we keep the parameters~\eqref{eq:core-parameters}--\eqref{eq:core-size} with $r_* = \max(r, r_A)$, $\varepsilon \le \varepsilon_0 = \lambda/4$, $\beta_0 = 2\log(2)/\lambda$, $Q = Q_{5\lambda/2}$, $\kappa_0 = \min\{\eta, \log 2\}$, and $c = \kappa_0 / 8$. Every estimate below uses only the global perturbation norm bound $\|V\| \le \varepsilon n$ in~\eqref{eq:perturbed-H}. For any operator $S$, we write $S(t) := e^{itH} S e^{-itH}$.

\subsection{Heisenberg-evolved local operators}

\begin{lemma}[Windows and commutators for evolved local operators]\label{lem:evolved}
Let $n \ge n_{\mathrm{loc}}$, let $\|S\| \le 1$ have support on at most $r_*$ qubits, and let $t \in \mathbb{R}$.
\begin{enumerate}
    \item[\textup{(a)}] For every real $j \ge 0$, $\|(I - Q_{(j+3)\lambda}) S(t) Q_{j\lambda}\| \le 2 e^{-\eta n}$.
    \item[\textup{(b)}] For every real $0 \le j \le 12$, $\|[D, S(t)] Q_{j\lambda}\| \le (6 + 4\varepsilon n |t|) e^{-\eta n}$.
    \item[\textup{(c)}] If $S_1, S_2$ satisfy the same hypotheses and $0 \le j \le 9$, then
    \[
        \bigl\|[D, S_1(t_1) S_2(t_2)] Q_{j\lambda}\bigr\| \le \bigl(16 + 4\varepsilon n(|t_1| + |t_2|)\bigr) e^{-\eta n}.
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $e^{itH}$ commutes with every $Q_a$, we may take $t = 0$. We split $S Q_{j\lambda} = S P_{(j+1)\lambda} Q_{j\lambda} + S (I - P_{(j+1)\lambda}) Q_{j\lambda}$. By Lemma~\ref{lem:local-commutator} and $B / n \le \lambda$ (which holds since $n \ge n_{\mathrm{loc}}$), we have $S P_{(j+1)\lambda} = P_{(j+2)\lambda} S P_{(j+1)\lambda}$. When we multiply on the left by $I - Q_{(j+3)\lambda}$ and apply Lemma~\ref{lem:windows} twice, we get
\[
    \bigl\|(I - Q_{(j+3)\lambda}) S Q_{j\lambda}\bigr\|
    \le \bigl\|(I - Q_{(j+3)\lambda}) P_{(j+2)\lambda}\bigr\| + \bigl\|(I - P_{(j+1)\lambda}) Q_{j\lambda}\bigr\|
    \le 2 e^{-\eta n}.
\]

(b) Since $[H_0, D] = 0$, by Lemma~\ref{lem:local-commutator} we have $[H, D] P_h = [V, D] P_h = 0$. For any real $k \le 15$, the gap is $h - k\lambda = (16 - k)\lambda \ge \lambda$, so by Lemma~\ref{lem:windows} we have
\[
    \|[H, D] Q_{k\lambda}\| = \|[V, D](I - P_h) Q_{k\lambda}\| \le 2\|V\| e^{-\eta n} \le 2\varepsilon n e^{-\eta n}.
\]
From Duhamel's identity $e^{-isH} D e^{isH} - D = -i \int_0^s e^{-iuH}[H, D]e^{iuH}\,du$ and $e^{iuH} Q_{k\lambda} = Q_{k\lambda} e^{iuH}$, we get
\begin{equation}\label{eq:duhamel}
    \bigl\|[D, e^{\pm isH}] Q_{k\lambda}\bigr\| \le 2\varepsilon n |s|\,e^{-\eta n} \qquad (k \le 15).
\end{equation}
We expand $[D, S(t)] = [D, e^{itH}] S e^{-itH} + e^{itH}[D, S]e^{-itH} + e^{itH} S [D, e^{-itH}]$ and multiply on the right by $Q_{j\lambda}$ ($0 \le j \le 12$). By Lemma~\ref{lem:local-commutator}, the middle term is $e^{itH}[D, S](I - P_h) Q_{j\lambda} e^{-itH}$, whose norm is at most $2 e^{-\eta n}$. By~\eqref{eq:duhamel}, the third term has norm at most $2\varepsilon n |t| e^{-\eta n}$. In the first term we insert $S Q_{j\lambda} = Q_{(j+3)\lambda} S Q_{j\lambda} + (I - Q_{(j+3)\lambda}) S Q_{j\lambda}$, and we apply~\eqref{eq:duhamel} at $k = j + 3 \le 15$ with part~(a) and $\|[D, e^{itH}]\| \le 2$, which adds at most $(4 + 2\varepsilon n |t|) e^{-\eta n}$. When we sum the three terms, we get $(6 + 4\varepsilon n |t|) e^{-\eta n}$.

(c) We expand $[D, S_1(t_1) S_2(t_2)] = [D, S_1(t_1)] S_2(t_2) + S_1(t_1)[D, S_2(t_2)]$. For the second term we use part~(b) at index $j$. In the first term we insert $S_2(t_2) Q_{j\lambda} = Q_{(j+3)\lambda} S_2(t_2) Q_{j\lambda} + (I - Q_{(j+3)\lambda}) S_2(t_2) Q_{j\lambda}$, and we apply part~(b) at index $j + 3 \le 12$ and part~(a) with $\|[D, S_1(t_1)]\| \le 2$.
\end{proof}

\subsection{Abstract bounded-first-moment filtered generators}

\begin{proposition}[Abstract filtered class]\label{prop:abstract}
Let $\{\mathcal{E}_{0 \to t}\}_{t \ge 0}$ be an absolutely continuous CPTP evolution with trace-annihilating generator $\mathcal{L}_t$ ($\mathcal{L}_t^\dagger(I) = 0$) fixing $\sigma_\beta$ for $\beta \ge \beta_0$. Suppose that for almost every $t \ge 0$, its adjoint admits a representation
\[
    \mathcal{L}_t^\dagger(X) = i[K_t, X] + \sum_k \int W_{t,k}(\tau)^\dagger\,X\,V_{t,k}(\tau)\,\mu_{t,k}(d\tau),
    \qquad K_t = \sum_l \int U_{t,l}(\tau)\,\nu_{t,l}(d\tau),
\]
where $\mu_{t,k}$ and $\nu_{t,l}$ are complex Radon measures, $\theta_t(\tau) \ge 0$ is measurable, and each operator $U_{t,l}(\tau)$, $V_{t,k}(\tau)$, $W_{t,k}(\tau)$ is a product of at most two Heisenberg-evolved operators $S(u_i)$ with $\|S\| \le 1$, $|\operatorname{supp}(S)| \le r_*$, and $|u_i| \le \theta_t(\tau)$. If the first-moment mass
\[
    \mathsf{M}_t := \sum_k \int \bigl(1 + \theta_t(\tau)\bigr)\,|\mu_{t,k}|(d\tau) + \sum_l \int \bigl(1 + \theta_t(\tau)\bigr)\,|\nu_{t,l}|(d\tau)
\]
is finite for almost every $t \ge 0$, then for every $n \ge n_{\mathrm{loc}}$ and almost every $t \ge 0$,
\[
    \|M_t\| \le 2 \mathsf{M}_t, \qquad
    \|M_t Q_{5\lambda/2}\| \le (16 + 8\varepsilon n)\,\mathsf{M}_t\,e^{-\eta n}.
\]
In particular, whenever $\operatorname*{ess\,sup}_{t \ge 0} \mathsf{M}_t \le K_0 n^{\alpha_0}$, Lemma~\ref{lem:transfer} yields Theorem~\ref{thm:main-filtered}\textup{(a)}.
\end{proposition}

\begin{proof}
Since $\mathcal{L}_t^\dagger(I) = 0$, we write
\[
    M_t = (\mathcal{L}_t^\dagger \otimes \mathrm{id}_R)(D) - (\mathcal{L}_t^\dagger \otimes \mathrm{id}_R)(I) D
    = i[K_t, D] + \sum_k \int W_{t,k}(\tau)^\dagger [D, V_{t,k}(\tau)]\,\mu_{t,k}(d\tau).
\]
Since $\|D\|$, $\|W_{t,k}(\tau)\|$, $\|V_{t,k}(\tau)\|$, and $\|U_{t,l}(\tau)\|$ are all at most $1$, we have $\|M_t\| \le 2\mathsf{M}_t$. If we multiply on the right by $Q_{5\lambda/2}$ and apply Lemma~\ref{lem:evolved}(b)--(c) with $j = 5/2 \le 9$ to each $[D, U_{t,l}(\tau)] Q_{5\lambda/2}$ and $[D, V_{t,k}(\tau)] Q_{5\lambda/2}$, then since $|u_1| + |u_2| \le 2\theta_t(\tau)$, we find
\[
    \|M_t Q_{5\lambda/2}\| \le \bigl(16 + 8\varepsilon n\bigr) \mathsf{M}_t\,e^{-\eta n}.
\]
By Lemma~\ref{lem:transfer} with $p(n) = (16 + 8\varepsilon_0 n) K_0 n^{\alpha_0}$, we obtain Theorem~\ref{thm:main-filtered}(a).
\end{proof}

\subsection{The Chen--Kastoryano--Gily\'en quantum Gibbs samplers}

In this subsection we study the Gaussian and shifted-Metropolis exact KMS-detailed-balance Lindbladians of Chen, Kastoryano, and Gily\'en~\cite{CKG25} built from $H = H_0 + V$. Since the shifted-Metropolis weight $\gamma_M(\omega)$ is not integrable as $\omega \to -\infty$, we cannot use the time-domain absolute-mass form of Proposition~\ref{prop:abstract} as it stands. Two elementary tools let us handle both samplers uniformly. First, when we shift the contour on the Gaussian time filter $f(t)$, we get Gaussian decay in negative frequency on low-energy states (Lemma~\ref{lem:oft}(c) and Corollary~\ref{cor:mass}). Second, an exact $\sinh$-kernel time integral for the energy-basis coherent term $B_\gamma$ lets us apply the Duhamel commutator bounds of Lemma~\ref{lem:evolved} (Propositions~\ref{prop:diss} and~\ref{prop:coh}). In Appendix~\ref{app:ckg} we give the proofs of Lemma~\ref{lem:oft}, Corollary~\ref{cor:mass}, and Propositions~\ref{prop:diss} and~\ref{prop:coh}.

We fix $\beta > 0$ and $\sigma_E = 1/\beta$ as in~\cite[Eqs.~(1.1)--(1.5), (1.8), (2.5)]{CKG25}, and we let $\{A^a\}_{a \in \mathcal{A}}$ be a finite family of jump operators, invariant under taking adjoints with multiplicities, that act on at most $r_A$ qubits and satisfy $\sum_{a \in \mathcal{A}} \|A^a\|^2 \le 1$. From that bound we have $\sum_a A^{a\dagger} A^a \le I$. As an example, the normalized single-site Paulis $A^{(x,\alpha)} = \sigma_x^\alpha / \sqrt{3n}$ obey $\sum_a A^{a\dagger} A^a = I$ and $\sum_a \|A^a\|^2 = 1$. We write the CKG Lindbladian as
\begin{equation}\label{eq:ckg}
    \mathcal{L}_\beta[\rho] = -i[B_\gamma, \rho] + \sum_{a \in \mathcal{A}} \int_{\mathbb{R}} \gamma(\omega) \left( \hat{A}^a(\omega) \rho \hat{A}^a(\omega)^\dagger - \frac{1}{2}\bigl\{\hat{A}^a(\omega)^\dagger \hat{A}^a(\omega), \rho\bigr\} \right) d\omega,
\end{equation}
where the operator Fourier transform is
\[
    \hat{A}^a(\omega) = \frac{1}{\sqrt{2\pi}} \int_{\mathbb{R}} A^a(t)\,e^{-i\omega t} f(t)\,dt,
    \qquad f(t) = \frac{e^{-t^2/\beta^2}}{\sqrt{\beta\sqrt{\pi/2}}}.
\]
By Gaussian integration we have $\|f\|_2 = 1$, $\|f\|_1 = (2\pi)^{1/4}\beta^{1/2}$, $\int |f(t)| |t|\,dt = \frac{\beta}{\sqrt{\pi}} \|f\|_1 < \beta \|f\|_1$, and $\int |f(t)|^2 t^2\,dt = \beta^2 / 4$. We take $\gamma$ to be either the Gaussian weight $\gamma_G(\omega) = \exp\!\bigl(-(\beta\omega + 1)^2/2\bigr)$ or the shifted-Metropolis weight $\gamma_M(\omega) = \exp\!\bigl(-\beta\max(\omega + \frac{1}{2\beta}, 0)\bigr)$, and we take the Hermitian coherent term $B_\gamma$ prescribed in the energy eigenbasis of $H$ by~\cite[Lemma~II.1 and Eq.~(2.5)]{CKG25}. By~\cite[Theorem~I.1]{CKG25}, both generators obey exact KMS detailed balance with respect to $\sigma_\beta(H)$, so we have $e^{t\mathcal{L}_\beta}(\sigma_\beta) = \sigma_\beta$ for all $t \ge 0$.

\begin{lemma}[Operator Fourier transform bounds]\label{lem:oft}
Let $n \ge n_{\mathrm{loc}}$, $b \ge 0$, and $E_{\min} := \min\operatorname{spec}(H) \ge -\varepsilon n$. For every $a \in \mathcal{A}$:
\begin{enumerate}
    \item[\textup{(a)}] \emph{Plancherel:} For any bounded measurable operator-valued function $F(t)$ and $\hat{F}(\omega) := (2\pi)^{-1/2} \int F(t) e^{-i\omega t} f(t)\,dt$,
    \[
        \int_{\mathbb{R}} \hat{F}(\omega)^\dagger \hat{F}(\omega)\,d\omega = \int_{\mathbb{R}} |f(t)|^2 F(t)^\dagger F(t)\,dt.
    \]
    \item[\textup{(b)}] \emph{Window and commutator:} For every real $j \ge 0$, $\sup_\omega \|(I - Q_{(j+3)\lambda}) \hat{A}^a(\omega) Q_{j\lambda}\| \le 2 \|A^a\|\,\|f\|_1 (2\pi)^{-1/2} e^{-\eta n}$. For every real $0 \le j \le 12$,
    \[
        \sup_{\omega \in \mathbb{R}} \bigl\|[D, \hat{A}^a(\omega)] Q_{j\lambda}\bigr\|
        \le \|A^a\|\,\|f\|_1 (2\pi)^{-1/2} (6 + 4\varepsilon n \beta)\,e^{-\eta n},
    \]
    and the same estimate holds for $\hat{A}^a(\omega)^\dagger$.
    \item[\textup{(c)}] \emph{Negative-frequency spectral tail:} For every $\omega < E_{\min} - b n$,
    \[
        \bigl\|\hat{A}^a(\omega) Q_b\bigr\| \le \|A^a\|\,\|f\|_1 (2\pi)^{-1/2} \exp\!\Bigl(-\frac{\beta^2}{4}(E_{\min} - b n - \omega)^2\Bigr).
    \]
\end{enumerate}
\end{lemma}

\begin{corollary}[Frequency mass]\label{cor:mass}
Let $\gamma \in \{\gamma_G, \gamma_M\}$, $b \ge 0$, and $p \in \{\tfrac{1}{2}, 1\}$. Then for every $a \in \mathcal{A}$ and $n \ge n_{\mathrm{loc}}$,
\[
    \int_{\mathbb{R}} \gamma(\omega) \bigl\|\hat{A}^a(\omega) Q_b\bigr\|^p\,d\omega
    \le \bigl(\|A^a\|\,\|f\|_1 (2\pi)^{-1/2}\bigr)^p \left((b + \varepsilon)n + \frac{8}{\beta}\right).
\]
\end{corollary}

\begin{proposition}[CKG dissipative part]\label{prop:diss}
Let $\gamma \in \{\gamma_G, \gamma_M\}$ and define the adjoint dissipator
\[
    \Phi_\gamma^\dagger(X) = \sum_{a \in \mathcal{A}} \int_{\mathbb{R}} \gamma(\omega)\Bigl(\hat{A}^a(\omega)^\dagger X \hat{A}^a(\omega) - \tfrac{1}{2}\bigl\{\hat{A}^a(\omega)^\dagger \hat{A}^a(\omega), X\bigr\}\Bigr)\,d\omega.
\]
Then for every $n \ge n_{\mathrm{loc}}$,
\[
    \bigl\|\Phi_\gamma^\dagger(D)\bigr\| \le 2, \qquad
    \bigl\|\Phi_\gamma^\dagger(D) Q_{5\lambda/2}\bigr\| \le C_1 (1 + \varepsilon_0)^2 (1 + \beta)^2 n^2\,e^{-\eta n / 2},
\]
where $C_1$ is an absolute constant.
\end{proposition}

\begin{proposition}[CKG coherent part from the energy-basis formula]\label{prop:coh}
Let $n \ge n_{\mathrm{loc}}$, $\beta > 0$, and $\gamma \in \{\gamma_G, \gamma_M\}$ (or indeed any measurable weight $\gamma : \mathbb{R} \to [0, 1]$). The corresponding CKG coherent term $B_\gamma$ prescribed by~\cite[Lemma~II.1 and Eq.~(2.5)]{CKG25} satisfies
\[
    \|B_\gamma\| \le C \log\bigl(2 + \beta\|H\|\bigr),
    \qquad
    \bigl\|[D, B_\gamma] Q_{5\lambda/2}\bigr\| \le C_\beta\,n^3\,e^{-\eta n},
\]
where $C$ is an absolute constant and $C_\beta$ depends only on $(\beta, \Delta, \varepsilon_0, \eta)$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main-filtered}]
We already proved part~\textup{(a)} in Proposition~\ref{prop:abstract}.

For part~\textup{(b)} we let $\mathcal{L} = \kappa \mathcal{L}_\beta$ with $\kappa \in (0, n^{c_0}]$ and $\mathcal{L}_\beta \in \{\mathcal{L}_\beta^{\mathrm{G}}, \mathcal{L}_\beta^{\mathrm{M}}\}$. By~\cite[Theorem~I.1]{CKG25}, $e^{t\mathcal{L}}$ fixes $\sigma_\beta(H)$. From Propositions~\ref{prop:diss} and~\ref{prop:coh}, we bound $M = (\mathcal{L}^\dagger \otimes \mathrm{id}_R)(D) = \kappa(i[B_\gamma, D] + \Phi_\gamma^\dagger(D))$ by
\begin{align*}
    \|M\| &\le \kappa\bigl(2 + 2 C \log(2 + \beta(\Delta + \varepsilon_0)n)\bigr), \\
    \|M Q_{5\lambda/2}\| &\le \kappa\bigl(C_1(1+\varepsilon_0)^2(1+\beta)^2 n^2 + C_\beta n^3\bigr) e^{-\eta n / 2}.
\end{align*}
Since $e^{-\eta n / 2} \le e^{-\kappa_0 n / 2}$, we apply Lemma~\ref{lem:transfer} with a polynomial bound $p(n)$ that depends only on $(\Delta, \varepsilon_0, \eta, \beta, c_0)$, and part~\textup{(b)} follows for all $n \ge n_2$ with $c = \kappa_0 / 8$ independent of $\beta$ and $c_0$.

For part~\textup{(c)} we take any state $\rho_0$ supported in $\operatorname{ran}(P_{\lambda/2} \otimes I_R)$, set $\sigma_0 := Q_{3\lambda/2} \rho_0 Q_{3\lambda/2}$, and write $\rho_t = e^{-itH}\rho_0 e^{itH}$ and $\sigma_t = e^{-itH}\sigma_0 e^{itH}$. By Lemma~\ref{lem:windows} we have $\|\rho_0 - \sigma_0\|_1 \le 2 \|(I - Q_{3\lambda/2}) P_{\lambda/2}\| \le 2 e^{-\eta n}$, and by unitary invariance we keep $\|\rho_t - \sigma_t\|_1 \le 2 e^{-\eta n}$ for all $t \in \mathbb{R}$. Since $e^{-itH}$ commutes with $Q_{3\lambda/2}$, we use the commutator bound in the proof of Lemma~\ref{lem:evolved}(b) (where $h - 3\lambda/2 \ge \lambda$) to find
\[
    \Bigl|\frac{d}{dt}\operatorname{Tr}(D \sigma_t)\Bigr|
    = \bigl|\operatorname{Tr}\bigl(i[H, D] Q_{3\lambda/2} \sigma_t\bigr)\bigr|
    \le \bigl\|[H, D] Q_{3\lambda/2}\bigr\|
    \le 2\varepsilon n\,e^{-\eta n}.
\]
We integrate from $0$ to $t$ for $|t| \le e^{\eta n / 2}$ and add the compression errors at $0$ and $t$ to get
\[
    \bigl|\operatorname{Tr}(D(\rho_t - \rho_0))\bigr|
    \le 4 e^{-\eta n} + 2\varepsilon n |t|\,e^{-\eta n}
    \le (4 + 2\varepsilon n)\,e^{-\eta n / 2}.
\]
If we take the supremum over contractions $A$ and apply the Hermitianization step of Lemma~\ref{lem:transfer}, then we arrive at the claimed diamond-norm bound.
\end{proof}

\begin{remark}
(i)~Our unitary bound in Theorem~\ref{thm:main-filtered}(c) complements the result of Lucas~\cite[Theorem~3.3]{Luc26}, who considered linear-confinement qLDPC codes under local-strength perturbed unitary dynamics at finite energy density. On a low-energy subspace, he proved that non-locally dressed logical operators are approximately conserved for times exponential in the confinement length, which is $\exp(\Omega(n))$ when the confinement range is linear. In Theorem~\ref{thm:main-filtered}(c) and in our linear-barrier extension in Theorem~\ref{thm:main-barrier}, we restrict initial states to $\operatorname{ran}(P_{\lambda/2})$, and we get exponential storage times and a uniform diamond-norm bound under $\|V\| \le \varepsilon n$ for a fixed unperturbed decoder.
(ii)~We make no claim for ideal infinite-time Davies generators, since their exact spectral jump projections can resolve exponentially small splittings of $H$ and need not belong to the Heisenberg-filtered class that we study here.
\end{remark}

\section{Explicit Code Families and Dynamical Consequences}\label{sec:instantiation}

\subsection{Explicit asymptotically good binary qLTC families}\label{sec:qltc-instances}

\begin{proof}[Proof of Theorem~\ref{thm:instantiation}\textup{(i)}]
By~\cite[Theorem~1.2]{CHLT26}, there are absolute constants $\alpha, \delta, \rho > 0$, an integer $\Delta_{\mathrm{CHLT}} \ge 1$, and a polynomial-time computable family of binary matrices $H_X \in \mathbb{F}_2^{m_X \times n}$ and $H_Z \in \mathbb{F}_2^{m_Z \times n}$ with $n \to \infty$ such that $H_X H_Z^T = 0$, $\mathrm{CSS}(H_X, H_Z) = [[n, k, d, \rho]]$ obeys $k \ge \alpha n$ and $d \ge \delta n$, every row and column of either matrix has Hamming weight at most $\Delta_{\mathrm{CHLT}}$, $m_X, m_Z = \Theta(n)$, and~\eqref{eq:normalized-checks} holds for $H_X$ and $H_Z$. Once we delete any zero rows, (Q1) holds with check weight $w = \Delta_{\mathrm{CHLT}}$ and combined qubit incidence $\Delta = 2\Delta_{\mathrm{CHLT}}$, (Q2) holds with $R_0 = \alpha$ and $d_0 = \delta$, and by Proposition~\ref{prop:qltc-soundness} we get (Q3) with $s = \rho\alpha / \Delta_{\mathrm{CHLT}} > 0$.

Alternatively, \cite[Theorem~4.14]{GGJ26} gives an explicit polynomial-time computable family of binary CSS codes $\{\mathcal{Q}_\nu\}$ of lengths $n_\nu \to \infty$ with $k \ge r_{\mathrm{rate}} n_\nu$, $d \ge \delta n_\nu$, check weight at most $w$, at most $w$ checks incident to every qubit (so $\Delta = w$), and normalized check Hamiltonian $\bar{H}_\nu = m_\nu^{-1} H_{0,\nu} \succeq (\sigma / n_\nu) D_{\mathcal{Q}_\nu}$. Once we delete any zero rows, we apply Proposition~\ref{prop:qltc-soundness} to get $m_\nu = m_{X,\nu} + m_{Z,\nu} \ge (2 r_{\mathrm{rate}} / w) n_\nu$, so $H_{0,\nu} = m_\nu \bar{H}_\nu \succeq (2 \sigma r_{\mathrm{rate}} / w) D_{\mathcal{Q}_\nu}$ and (Q1)--(Q3) hold with $s = 2 \sigma r_{\mathrm{rate}} / w > 0$.

We set $r_* = \max(r, r_{\mathrm{dyn}}, r_A)$ and apply Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered} to either family, which proves Theorem~\ref{thm:instantiation}(i) with $T_0 = \beta_0^{-1}$ and common exponent $c = \kappa_0 / 8$.
\end{proof}

\subsection{Exponential mixing-time lower bound and KMS spectral-gap collapse}\label{sec:mixing-gap}

\begin{proof}[Proof of Theorem~\ref{thm:instantiation}\textup{(ii)}]
We fix $T \in (0, T_0]$ (so $\beta = T^{-1} \ge \beta_0$) and $\varepsilon \in [0, \varepsilon_0]$, and we let $\{\mathcal{E}_{0 \to t}\}_{t \ge 0}$ be any evolution that satisfies Theorem~\ref{thm:main-local} or Theorem~\ref{thm:main-filtered}(a)--(b) with stationary state $\sigma_\beta = e^{-\beta H}/Z_\beta$. Then for all large $n$ and all $0 \le t \le e^{c n}$, we have $\|\mathcal{D} \circ \mathcal{E}_{0 \to t} \circ \mathcal{E}_{\mathrm{enc}} - \mathrm{id}\|_\diamond \le e^{-c n}$.

For any $x \in \{0, 1\}^k$ we write $\rho_0^{(x)} = \mathcal{E}_{\mathrm{enc}}(|x\rangle\langle x|)$ and $\rho_t^{(x)} = \mathcal{E}_{0 \to t}(\rho_0^{(x)})$, so that $\|\mathcal{D}(\rho_t^{(x)}) - |x\rangle\langle x|\|_1 \le e^{-c n}$ for all $0 \le t \le e^{c n}$. If $x \neq y \in \{0, 1\}^k$, then by trace-norm contractivity of $\mathcal{D}$ and the triangle inequality we have
\[
    \|\rho_t^{(x)} - \rho_t^{(y)}\|_1
    \ge \|\mathcal{D}(\rho_t^{(x)}) - \mathcal{D}(\rho_t^{(y)})\|_1
    \ge \bigl\||x\rangle\langle x| - |y\rangle\langle y|\bigr\|_1 - 2 e^{-c n}
    = 2(1 - e^{-c n}).
\]
All $2^k$ evolved bare codewords are therefore pairwise separated at trace distance $\frac{1}{2}\|\rho_t^{(x)} - \rho_t^{(y)}\|_1 \ge 1 - e^{-c n}$. Hence
\[
    \max_{b \in \{x, y\}} \frac{1}{2}\|\rho_t^{(b)} - \sigma_\beta\|_1
    \ge \frac{1}{4}\|\rho_t^{(x)} - \rho_t^{(y)}\|_1
    \ge \frac{1}{2}(1 - e^{-c n}).
\]
For any fixed $\epsilon \in (0, 1/2)$ and all large $n$ where $\frac{1}{2}(1 - e^{-c n}) > \epsilon$, we conclude that $t_{\mathrm{mix}}^{\diamond}(\epsilon) \ge t_{\mathrm{mix}}^{\mathrm{Tr}}(\epsilon) \ge \exp(c n)$.
\end{proof}

From this pairwise separation of bare codewords we derive the KMS spectral-gap collapse in Theorem~\ref{thm:instantiation}\textup{(iii)} by a standard $L^2(\sigma_\beta)$ contraction argument, which we give in Appendix~\ref{app:extra}.

\begin{remark}[Role of macroscopic low-energy windows]\label{rem:global-soundness}
Cluster-expansion proofs of thermal stability~\cite{DRLV26,LMF26,YLKR26} control the perturbed Gibbs state locally using syndrome-removability or erasure geometry. In~\cite[Section~S12.3]{LMF26} the global grouping introduces a prefactor $n^{h+1}$ where $h$ grows with the number of logical qubits, whereas~\cite{YLKR26} covers constant-rate four-dimensional hypergraph products where the sub-exponential mixing lower bounds reflect subextensive distances and energy barriers. In the bottleneck proof of~\cite[Theorem~S\,III.4]{RPBK26}, Eqs.~(S51), (S64), and~(S66) multiply a spectral-window tail by $e^{\Omega(\beta)n}$, which is why their sufficient threshold $g^*(\beta)$ vanishes as $T \to 0$. In our proof we use global qLTC soundness (Q3), and in Section~\ref{sec:barrier} a linear Pauli energy barrier, so that we have exact local commutator invariance on a macroscopic window $P_h = \mathbf{1}\{H_0 \le h n\}$ whose width is $h n = \Theta(n)$. Since $h n$ matches the extensive scaling of $\|V\| \le \varepsilon n$ and of the entropy $n \log 2$, when we compress onto $Q_{3\lambda/2}$ before Gibbs domination we keep the error $2e^{-\eta n}$ outside $e^{3\beta\lambda n/2}$, and we get a $\beta$-independent threshold $\varepsilon_0$, exponential-in-$n$ lifetimes, and no loss in the logical dimension $2^k$.
\end{remark}

\section{Extension to Arbitrary Stabilizer Codes with a Linear Energy Barrier}\label{sec:barrier}

In Sections~\ref{sec:windows}--\ref{sec:instantiation} we rely on the code only through three properties of $H_0$ and of the fixed decoder $\mathcal{D}$.
\begin{enumerate}
    \item[\textup{(P1)}] $H_0 = \sum_{a=1}^m \frac{I - C_a}{2}$ is a sum of commuting nontrivial Pauli check projectors ($C_a \neq \pm I$) whose maximum check weight is $\le w$ and whose combined qubit incidence is $\le \Delta$, which implies $m \le \Delta n$.
    \item[\textup{(P2)}] $\mathcal{D} : \mathcal{B}(\mathcal{H}_{\mathrm{phys}}) \to \mathcal{B}(\mathcal{H}_{\mathrm{log}})$ is a CPTP map with $\mathcal{D} \circ \mathcal{E}_{\mathrm{enc}} = \mathrm{id}_{\mathcal{B}(\mathcal{H}_{\mathrm{log}})}$ whose Heisenberg adjoint $D = (\mathcal{D}^\dagger \otimes \mathrm{id}_R)(A)$ commutes with $H_0$ and obeys $\|D\| \le \|A\|$.
    \item[\textup{(P3)}] We have $[D, T \otimes I_R](P_h \otimes I_R) = 0$ for every operator $T$ whose support has $\le r_*$ qubits, for a constant energy density $h > 0$.
\end{enumerate}
If we drop global soundness, then low-energy syndromes can form disconnected metastable islands that are separated from the code space by a macroscopic barrier, where minimum-weight decoding need not be locally invariant. We therefore build a fixed unperturbed reachability-component decoder that decodes any syndrome that we can reach below the barrier along a low-energy path, and maps unreachable islands to a fixed reference state. In this section we show that \textup{(P1)} and a linear Pauli energy barrier imply \textup{(P2)--(P3)} for our decoder, so we extend Theorems~\ref{thm:main-local}--\ref{thm:main-filtered} and the dynamical conclusions of Theorem~\ref{thm:instantiation}\textup{(ii)--(iii)} to any bounded-degree stabilizer code (CSS or not) whose energy barrier is linear.

\subsection{Pauli energy barrier and reachability-component decoding}

We let $\mathcal{Q} = [[n, k, d]]$ be any Pauli stabilizer code on $n$ qubits with $k \ge 1$ logical qubits and commuting Hermitian Pauli check generators $\{C_a\}_{a=1}^m \subset \mathcal{P}_n$ ($C_a^2 = I$, $C_a \neq \pm I$, generating a stabilizer group $\mathcal{S}$ with $-I \notin \mathcal{S}$) that satisfies \textup{(P1)}. We write $\mathcal{N}(\mathcal{S}) = \{P \in \mathcal{P}_n : [P, C_a] = 0 \ \forall a\}$ for the Pauli normalizer; since $k \ge 1$, the set $\mathcal{N}(\mathcal{S}) \setminus \langle i\rangle \mathcal{S}$ is nonempty. For any Pauli string $P \in \mathcal{P}_n$ we denote its syndrome by $\sigma(P) \in \mathbb{F}_2^m$ (so $\sigma(P)_a = 1$ iff $P C_a = -C_a P$) and its violated-check energy by $E(P) := |\sigma(P)|$.

A \emph{single-qubit Pauli path} from $I$ to $L \in \mathcal{P}_n$ is a finite sequence $I = P_0, P_1, \dots, P_\ell = L$ in $\mathcal{P}_n$ in which each step $P_t P_{t-1}^\dagger$ acts nontrivially on at most one qubit. We define the \emph{Pauli energy barrier} of $(H_0, \mathcal{Q})$ by
\begin{equation}\label{eq:pauli-barrier}
    E_{\mathrm{bar}} := \min_{L \in \mathcal{N}(\mathcal{S}) \setminus \langle i\rangle \mathcal{S}} \;\min_{\substack{\text{single-qubit path}\\ I = P_0, \dots, P_\ell = L}} \;\max_{0 \le t \le \ell} E(P_t).
\end{equation}
We assume $E_{\mathrm{bar}} \ge b n$ for a constant $b > 0$ independent of $n$. As an example, suppose a stabilizer code has linear distance $d \ge d_0 n$ and linear energy confinement over a linear-size range, meaning that $E(P) \ge \kappa\,\mathrm{dist}(P, \mathcal{N}(\mathcal{S}))$ whenever $\mathrm{dist}(P, \mathcal{N}(\mathcal{S})) \le \gamma n$ modulo phase. Then it obeys $E_{\mathrm{bar}} \ge \kappa \min(\lfloor d/2 \rfloor, \lfloor \gamma n \rfloor) = \Omega(n)$. Indeed, along any single-qubit path from $I$ to $L \in \mathcal{N}(\mathcal{S}) \setminus \langle i\rangle\mathcal{S}$, the distance $\mathrm{dist}(P_t, \langle i\rangle\mathcal{S})$ changes by at most $1$ per step, starts at $0$, and ends at least $d$. At the first step where it reaches $t_0 := \min(\lfloor d/2 \rfloor, \lfloor \gamma n \rfloor)$, the triangle inequality places every nontrivial logical coset at distance at least $d - t_0 \ge t_0$, so we have $\mathrm{dist}(P_t, \mathcal{N}(\mathcal{S})) = t_0$ and $E(P_t) \ge \kappa t_0$.

We set $h = b/2$, $\lambda = h/16 = b/32$, $E_* := \lfloor \frac{3}{4} b n \rfloor$, and $n_{\mathrm{loc}}^{\mathrm{bar}} := 1 + \lceil\max\{4(r_* \Delta + 1)/b,\, B/\lambda\}\rceil$. For every $n \ge n_{\mathrm{loc}}^{\mathrm{bar}}$ we have $B/n \le \lambda$ and $\frac{3}{4} b n - 1 > \frac{1}{2} b n + r_* \Delta$, so that
\begin{equation}\label{eq:barrier-gap}
    h n + r_* \Delta \le E_* < E_{\mathrm{bar}}.
\end{equation}
We define the set of \emph{low-barrier reachable syndromes} by
\begin{align*}
    \Sigma_{\mathrm{reach}} := \Bigl\{ j \in \operatorname{im}(\sigma) :\ &\exists \text{ single-qubit Pauli path } I = P_0, \dots, P_\ell \\
    &\text{with } \sigma(P_\ell) = j \text{ and } \max_{0 \le t \le \ell} E(P_t) \le E_* \Bigr\}.
\end{align*}
Clearly $0 \in \Sigma_{\mathrm{reach}}$. For any $j \in \Sigma_{\mathrm{reach}}$ we fix once and for all a Hermitian Pauli string $E_j \in \mathcal{P}_n$ (with $E_0 = I$) that is reached by a single-qubit path of maximum energy at most $E_*$ and obeys $\sigma(E_j) = j$. We also fix an arbitrary reference logical state $\tau_0 \in \mathfrak{S}(\mathcal{H}_{\mathrm{log}})$, let $W : \mathcal{H}_{\mathrm{log}} \hookrightarrow \mathcal{C} = \ker H_0$ be the bare encoding isometry, and let $\Pi_j$ be the orthogonal projector onto the syndrome sector $\mathcal{H}_j = \{|\psi\rangle : C_a |\psi\rangle = (-1)^{j_a} |\psi\rangle \ \forall a\}$.

\begin{definition}[Reachability-component decoder]\label{def:reach-decoder}
The \emph{reachability-component decoder} $\mathcal{D}_{\mathrm{reach}} : \mathcal{B}(\mathcal{H}_{\mathrm{phys}}) \to \mathcal{B}(\mathcal{H}_{\mathrm{log}})$ is the fixed unperturbed CPTP map (with no computational efficiency claim)
\begin{equation}\label{eq:reach-decoder}
    \mathcal{D}_{\mathrm{reach}}(\rho) := \sum_{j \in \Sigma_{\mathrm{reach}}} W^\dagger E_j \Pi_j \rho \Pi_j E_j W \;+\; \sum_{l \in \operatorname{im}(\sigma) \setminus \Sigma_{\mathrm{reach}}} \operatorname{Tr}(\Pi_l \rho)\,\tau_0.
\end{equation}
\end{definition}

On Pauli strings modulo phase, the binary symplectic form is nondegenerate, so the syndrome map $\sigma$ has rank $n - k$ and an image of size $2^{n-k}$. Every $j \in \operatorname{im}(\sigma)$ admits a Pauli representative $P$ that maps $\mathcal{C}$ unitarily onto $\mathcal{H}_j$. By dimension count we therefore have $\sum_{j \in \operatorname{im}(\sigma)} \Pi_j = I$, and for every $j \in \Sigma_{\mathrm{reach}}$ we have $E_j \Pi_j E_j = \Pi_0 = W W^\dagger$. Since $\operatorname{Tr}(\tau_0) = 1$, $\mathcal{D}_{\mathrm{reach}}$ is CPTP, satisfies $\mathcal{D}_{\mathrm{reach}} \circ \mathcal{E}_{\mathrm{enc}} = \mathrm{id}_{\mathcal{B}(\mathcal{H}_{\mathrm{log}})}$, and has a Heisenberg adjoint that commutes with $H_0 = \sum_j |j| \Pi_j$, which gives us \textup{(P2)}.

\begin{lemma}[Local commutator invariance under a linear Pauli energy barrier]\label{lem:barrier-commutator}
Assume \textup{(P1)}, $k \ge 1$, $E_{\mathrm{bar}} \ge b n$, and $n \ge n_{\mathrm{loc}}^{\mathrm{bar}}$ (so~\eqref{eq:barrier-gap} holds). For every reference space $\mathcal{H}_R$, every contraction $A \in \mathcal{B}(\mathcal{H}_{\mathrm{log}} \otimes \mathcal{H}_R)$, and every operator $T \in \mathcal{B}(\mathcal{H}_{\mathrm{phys}})$ supported on at most $r_*$ qubits, setting $D_{\mathrm{reach}} := (\mathcal{D}_{\mathrm{reach}}^\dagger \otimes \mathrm{id}_R)(A)$ yields
\[
    \bigl[ D_{\mathrm{reach}},\, T \otimes I_R \bigr] (P_h \otimes I_R) = 0.
\]
\end{lemma}

In Appendix~\ref{app:extra} we prove Lemma~\ref{lem:barrier-commutator}, where we show that reachability representatives are unique up to stabilizers and treat reachable and unreachable syndromes separately.

\begin{proof}[Proof of Theorem~\ref{thm:main-barrier}]
By Definition~\ref{def:reach-decoder} and Lemma~\ref{lem:barrier-commutator}, properties \textup{(P1)--(P3)} hold with $h = b/2$ and $B/n \le \lambda$ whenever $n \ge n_{\mathrm{loc}}^{\mathrm{bar}}$. Since in Sections~\ref{sec:windows}--\ref{sec:filtered} we use the code only through \textup{(P1)--(P3)} and $m \le \Delta n$, Theorems~\ref{thm:main-local} and~\ref{thm:main-filtered} hold for $\mathcal{D}_{\mathrm{reach}}$ with these parameters. Next we let $\mathcal{F} = \mathcal{N} \circ \mathcal{E}_{\mathrm{enc}}$ for a pre-storage noise channel whose Kraus operators lie in the linear span of Pauli strings $F$ whose weight is at most $\lfloor \lambda n / (2\Delta) \rfloor$. If we build the single-qubit path that applies each non-identity single-qubit factor of $F$ once, then every step stays at energy at most $\lambda n / 2 \le E_*$, which gives $\sigma(F) \in \Sigma_{\mathrm{reach}}$. By the uniqueness step in Appendix~\ref{app:extra} we have $E_{\sigma(F)} F \in \langle i\rangle\mathcal{S}$, and when we repeat the Kraus-linearity calculation at the end of Section~\ref{sec:local} we get $\mathcal{D}_{\mathrm{reach}} \circ \mathcal{F} = \mathrm{id}$. Since $k \ge 1$, there are distinct computational-basis strings $x \neq y \in \{0, 1\}^k$, so the proofs of Theorem~\ref{thm:instantiation}\textup{(ii)--(iii)} apply verbatim with $m \le \Delta n$.
\end{proof}

\section{Discussion}\label{sec:discussion}

In Lemma~\ref{lem:local-commutator} we use the minimum-weight corrections $E_j$ only through the condition $E_{j'}^\dagger F E_j \in \langle i\rangle \mathcal{S}$ whenever $|j| \le h n$ and $\mathrm{wt}(F) \le r_*$. If a fixed syndrome decoder has \emph{coset-correct} corrections on all syndromes with $|j| \le h n + r_* \Delta$ (including an efficient decoder when one is available), meaning that its corrections lie in the same stabilizer coset as a minimum-weight correction, then our proofs of Lemma~\ref{lem:local-commutator}, pre-storage Pauli-span recovery, and Theorems~\ref{thm:main-local}--\ref{thm:instantiation} hold verbatim for it.

A main limitation of our proof is that in Proposition~\ref{prop:confinement} we assume exact stationarity $\mathcal{E}_{0 \to t}(\sigma_\beta) = \sigma_\beta$. Suppose a channel fixes $\sigma_\beta$ only up to a trace-norm error $\|\mathcal{E}_{0 \to t}(\sigma_\beta) - \sigma_\beta\|_1 \le \nu$. Then $\mathcal{E}_{0 \to t}(e^{-\beta H}) - e^{-\beta H} = Z_\beta(\mathcal{E}_{0 \to t}(\sigma_\beta) - \sigma_\beta)$, so when we dominate the compressed state by $e^{3\beta\lambda n/2} e^{-\beta H}$ we pick up a factor $e^{3\beta\lambda n/2} Z_\beta \nu$ where $Z_\beta \ge 2^k$ already at $V = 0$, and our confinement argument no longer applies unless $\nu$ is exponentially small in $\beta n$. Unrestricted approximate stationarity alone does not suffice in general. Under $\|V\| \le \varepsilon n$, if we bias an auxiliary check qubit with energy $-\varepsilon n$ on its excited level, then the bare code sector is exponentially unlikely in $\sigma_\beta$, and a bounded-rate local evolution whose Gibbs residual is exponentially small may rotate a logical state.

Ideal infinite-time Davies generators preserve $\sigma_\beta$ exactly, though they need not belong to the Heisenberg-filtered class that we study (Remark~5.7(ii)), and their behavior under generic weak perturbations, which split the code-space degeneracy, is not controlled by our argument. For the four-dimensional toric code with thermal encoding under local-strength perturbations, Liu, Ma, and Fang~\cite[Proposition~S5]{LMF26} absorb approximate Gibbs stationarity additively, whereas the analogous question for concrete physical approximate samplers on good qLTCs is open.

\begin{openquestion}[Finite-precision CKG and finite-time Davies samplers]\label{oq:approx-gibbs}
Under local-strength perturbations $\sup_i \sum_{X \ni i} \|v_X\| \le \varepsilon_0$, do the bare-input exponential storage bounds of Theorems~\ref{thm:main-local}--\ref{thm:main-filtered} persist for concrete finite-precision implementations of the CKG quantum Gibbs samplers and for finite-time weak-coupling Davies generators of $H_0 + V$, with a truncation tolerance that does not decay exponentially in $\beta n$?
\end{openquestion}

\appendix
\section{Proofs for the CKG quantum Gibbs samplers}\label{app:ckg}

In this appendix, we prove the frequency-space and energy-basis estimates for the Chen--Kastoryano--Gily\'en samplers stated in Section~\ref{sec:filtered}. We keep the notation and standing assumptions of that section.

\begin{proof}[Proof of Lemma~\ref{lem:oft}]
(a) Since $f \in L^2(\mathbb{R})$ and $F$ is bounded, the map $\omega \mapsto \hat{F}(\omega)$ is the entrywise Fourier transform of $t \mapsto f(t) F(t)$ in $L^2(\mathbb{R}; \mathcal{B}(\mathcal{H}_{\mathrm{phys}} \otimes \mathcal{H}_R))$, so applying Plancherel entrywise yields the identity.

(b) We integrate Lemma~\ref{lem:evolved}(a)--(b) against $(2\pi)^{-1/2}|f(t)|$ and use $\int |f(t)||t|\,dt \le \beta \|f\|_1$. For $\hat{A}^a(\omega)^\dagger$, we write $\hat{A}^a(\omega)^\dagger = (2\pi)^{-1/2}\int (A^a)^\dagger(t) e^{i\omega t} f(t)\,dt$ and apply the same estimate to $(A^a)^\dagger$.

(c) The integrand $z \mapsto f(z) e^{-i\omega z} e^{iHz} A^a e^{-iHz} Q_b$ is entire and has Gaussian decay as $|\operatorname{Re} z| \to \infty$, uniformly on horizontal strips. We shift the contour to $z = t + i\tau$ with $\tau > 0$. Along this line, we have $|f(t + i\tau)| = e^{\tau^2/\beta^2} |f(t)|$, $|e^{-i\omega(t+i\tau)}| = e^{\omega\tau}$, $\|e^{iH(t+i\tau)}\| = \|e^{-\tau H}\| = e^{-E_{\min}\tau}$, and $\|e^{-iH(t+i\tau)} Q_b\| = \|e^{\tau H} Q_b\| \le e^{b n \tau}$. Hence
\[
    \bigl\|\hat{A}^a(\omega) Q_b\bigr\| \le \|A^a\|\,\|f\|_1 (2\pi)^{-1/2} \exp\!\bigl(\tau^2/\beta^2 - \tau(E_{\min} - b n - \omega)\bigr).
\]
Setting $\tau = \frac{\beta^2}{2}(E_{\min} - b n - \omega) > 0$, we obtain the claimed Gaussian tail.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mass}]
For $\gamma_G$, we use $\int \gamma_G(\omega)\,d\omega = \sqrt{2\pi}/\beta < 8/\beta$ together with $\|\hat{A}^a(\omega)\| \le \|A^a\|\,\|f\|_1 (2\pi)^{-1/2}$. For $\gamma_M$, we set $\omega_* := \min\{E_{\min} - b n,\, -1/(2\beta)\}$ and split $\mathbb{R}$ into three disjoint intervals:
\begin{enumerate}
    \item $\omega \ge -1/(2\beta)$, where $\int_{-1/(2\beta)}^\infty \gamma_M(\omega)\,d\omega = 1/\beta$;
    \item $\omega_* \le \omega < -1/(2\beta)$, an interval of length $-1/(2\beta) - \omega_* \le \max(0, b n - E_{\min}) \le (b + \varepsilon)n$, where $\gamma_M \le 1$;
    \item $\omega < \omega_* \le E_{\min} - b n$, where $\gamma_M \le 1$ and Lemma~\ref{lem:oft}(c) gives a Gaussian tail integral bounded by $\int_0^\infty e^{-p\beta^2 u^2 / 4}\,du = \sqrt{\pi}/(\sqrt{p}\beta) \le \sqrt{2\pi}/\beta$.
\end{enumerate}
Since $(1 + \sqrt{2\pi})/\beta < 8/\beta$, summing the three contributions completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:diss}]
First, $X \mapsto \sum_a \int \gamma(\omega) \hat{A}^a(\omega)^\dagger X \hat{A}^a(\omega)\,d\omega$ is completely positive. By $0 \le \gamma \le 1$ and Lemma~\ref{lem:oft}(a), we have
\[
    \Bigl\|\sum_a \int_{\mathbb{R}} \gamma(\omega) \hat{A}^a(\omega)^\dagger \hat{A}^a(\omega)\,d\omega\Bigr\|
    \le \Bigl\|\sum_a \int_{\mathbb{R}} |f(t)|^2 A^a(t)^\dagger A^a(t)\,dt\Bigr\|
    \le \sum_a \|A^a\|^2 \le 1.
\]
Since $\|D\| \le 1$, we obtain $\|\Phi_\gamma^\dagger(D)\| \le 2$.

Next, we use the algebraic identity (which does not assume $D$ is Hermitian)
\[
    \Phi_\gamma^\dagger(D) = \frac{1}{2} \sum_a \int_{\mathbb{R}} \gamma(\omega)\,\hat{A}^a(\omega)^\dagger [D, \hat{A}^a(\omega)]\,d\omega - \frac{1}{2} \sum_a \int_{\mathbb{R}} \gamma(\omega)\,[D, \hat{A}^a(\omega)^\dagger] \hat{A}^a(\omega)\,d\omega.
\]
\emph{First term.} By operator Cauchy--Schwarz for $\sum_a \int X_a(\omega)^\dagger Y_a(\omega)\,d\mu(\omega)$ and $0 \le \gamma \le 1$,
\[
    \Bigl\|\sum_a \int \gamma\,\hat{A}^{a\dagger}[D, \hat{A}^a] Q_{5\lambda/2}\Bigr\|
    \le \Bigl\|\sum_a \int \hat{A}^{a\dagger} \hat{A}^a\Bigr\|^{1/2}
        \Bigl\|\sum_a \int Q_{5\lambda/2}[D, \hat{A}^a]^\dagger [D, \hat{A}^a] Q_{5\lambda/2}\Bigr\|^{1/2}.
\]
The first factor is at most $1$ by Lemma~\ref{lem:oft}(a). We apply Lemma~\ref{lem:oft}(a) to $F(t) = [D, A^a(t)] Q_{5\lambda/2}$ and then Lemma~\ref{lem:evolved}(b) at $j = 5/2 \le 12$ (rescaled by $\|A^a\|$), together with $\int |f|^2 t^2\,dt = \beta^2 / 4$, to bound the second factor by
\[
    \Bigl(\sum_a \|A^a\|^2 \int |f(t)|^2 (6 + 4\varepsilon n |t|)^2\,dt\Bigr)^{1/2} e^{-\eta n}
    \le (6 + 2\varepsilon n \beta)\,e^{-\eta n}.
\]

\emph{Second term.} We insert $I = Q_{11\lambda/2} + (I - Q_{11\lambda/2})$ and split
\[
    [D, \hat{A}^{a\dagger}] \hat{A}^a Q_{5\lambda/2}
    = [D, \hat{A}^{a\dagger}] Q_{11\lambda/2} \hat{A}^a Q_{5\lambda/2}
      + [D, \hat{A}^{a\dagger}] (I - Q_{11\lambda/2}) \hat{A}^a Q_{5\lambda/2}.
\]
Set $K_a := \|A^a\|\,\|f\|_1 (2\pi)^{-1/2}$. By Lemma~\ref{lem:oft}(b) at $j = 11/2 \le 12$, the first piece has norm at most $K_a (6 + 4\varepsilon n \beta) e^{-\eta n} \|\hat{A}^a(\omega) Q_{5\lambda/2}\|$. For the second piece, we have $\|[D, \hat{A}^{a\dagger}]\| \le 2 K_a$, and Lemma~\ref{lem:oft}(b) at $j = 5/2$ together with $\min\{u, v\} \le \sqrt{uv}$ yields
\[
    \bigl\|(I - Q_{11\lambda/2}) \hat{A}^a(\omega) Q_{5\lambda/2}\bigr\|
    \le \min\bigl\{ 2 K_a e^{-\eta n},\ \|\hat{A}^a(\omega) Q_{5\lambda/2}\| \bigr\}
    \le \sqrt{2 K_a}\,e^{-\eta n / 2} \|\hat{A}^a(\omega) Q_{5\lambda/2}\|^{1/2}.
\]
We integrate both pieces against $\gamma(\omega)$ using Corollary~\ref{cor:mass} with $b = 5\lambda/2$ and $p \in \{1, \tfrac{1}{2}\}$, which produces for every $a$ a prefactor $K_a^2 = \|A^a\|^2 \|f\|_1^2 / (2\pi) = \|A^a\|^2 \beta / \sqrt{2\pi}$. Summing over $a$ via $\sum_a \|A^a\|^2 \le 1$ and $5\lambda/2 = 10 \varepsilon_0$ yields the stated bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coh}]
We define
\[
    K := \sum_{a \in \mathcal{A}} \int_{\mathbb{R}} \gamma(\omega)\,\hat{A}^a(\omega)^\dagger \hat{A}^a(\omega)\,d\omega.
\]
By $0 \le \gamma \le 1$ and Lemma~\ref{lem:oft}(a), we have $0 \le K \le I$. In an orthonormal energy eigenbasis $H |i\rangle = E_i |i\rangle$, the prescription of~\cite[Lemma~II.1 and Eq.~(2.5)]{CKG25} reads
\begin{equation}\label{eq:ckg-energy}
    (B_\gamma)_{ij} = \frac{i}{2}\tanh\!\left(\frac{\beta(E_i - E_j)}{4}\right) K_{ij}.
\end{equation}
Each summand of $K_{ij}$ through an intermediate eigenstate $|l\rangle$ uses Bohr frequencies $\nu_1 = E_l - E_j$ and $\nu_2 = E_l - E_i$, whose difference $\nu_1 - \nu_2 = E_i - E_j$ produces the same multiplier for every term. By~\cite[Lemma~II.1]{CKG25}, $B_\gamma$ is determined only up to adding a real multiple of the identity, which changes neither $\mathcal{L}_\beta$ nor any commutator below, so we fix~\eqref{eq:ckg-energy}. Writing $K(t) := e^{itH} K e^{-itH}$, we obtain the time-domain form
\begin{equation}\label{eq:ckg-time}
    B_\gamma = \frac{1}{\beta} \int_0^\infty \frac{K(t) - K(-t)}{\sinh(2\pi t / \beta)}\,dt.
\end{equation}
To check~\eqref{eq:ckg-time} entrywise, note that $(K(t) - K(-t))_{ij} = 2i \sin((E_i - E_j)t) K_{ij}$. Substituting $x = 2\pi t / \beta$ reduces~\eqref{eq:ckg-time} to the scalar identity $\int_0^\infty \frac{\sin(ux)}{\sinh x}\,dx = \frac{\pi}{2}\tanh(\frac{\pi u}{2})$ at $u = \beta(E_i - E_j)/(2\pi)$. Both sides vanish at $u = 0$. For $u \neq 0$, we expand $\frac{1}{\sinh x} = 2\sum_{j \ge 0} e^{-(2j+1)x}$ and integrate term by term (justified by absolute integrability against $|\sin(ux)|$) to obtain $2u \sum_{j \ge 0} ((2j+1)^2 + u^2)^{-1}$. Conversely, we expand $g(x) := \sinh(u(\pi/2 - x))/(u\cosh(u\pi/2))$ on $[0, \pi/2]$ in an odd-frequency cosine series (even at $0$, odd at $\pi/2$). Integrating by parts twice with $g'' = u^2 g$, $g'(0) = -1$, and $g(\pi/2) = 0$ yields Fourier coefficients $4/(\pi((2j+1)^2 + u^2))$, and evaluating the absolutely convergent series at $x = 0$ yields $g(0) = \tanh(\pi u/2)/u = \frac{4}{\pi}\sum_{j \ge 0}((2j+1)^2 + u^2)^{-1}$.

Since $\|K\| \le 1$, we have $\|K(t) - K(-t)\| \le \min(2,\, 4\|H\| t)$ for all $t > 0$. We split~\eqref{eq:ckg-time} at $t = \beta / (1 + \beta\|H\|)$ and $t = \beta$, and use $\sinh x \ge x$ ($x > 0$) and $\int_a^\infty (\sinh x)^{-1}\,dx = \log\coth(a/2) \le \log(1 + 2/a)$, to obtain $\|B_\gamma\| \le C\log(2 + \beta\|H\|)$.

To bound $\|[D, B_\gamma] Q_{5\lambda/2}\|$, we split~\eqref{eq:ckg-time} at $t_0 := \beta e^{-\eta n}$. On $(0, t_0)$, the bounds $\|K(t) - K(-t)\| \le 4\|H\| t$, $\|D\| \le 1$, and $\sinh(2\pi t/\beta) \ge 2\pi t/\beta$ contribute at most $\frac{4}{\pi}\beta\|H\| e^{-\eta n}$. For $t \ge t_0$, we set $W := 2\|H\| + \frac{2\sqrt{\eta n}}{\beta}$ and let $K_W$ be the integral for $K$ restricted to $|\omega| \le W$. Shifting the contour in Lemma~\ref{lem:oft}(c) to $\operatorname{Im} z = \tau = -\operatorname{sgn}(\omega)\frac{\beta^2}{2}(|\omega| - 2\|H\|)$ and using $\|e^{\pm \tau H}\| \le e^{|\tau|\|H\|}$, we have for all $|\omega| > 2\|H\|$,
\[
    \|\hat{A}^a(\omega)\| \le \frac{\|A^a\|\,\|f\|_1}{\sqrt{2\pi}}\,\exp\!\Bigl(-\frac{\beta^2}{4}(|\omega| - 2\|H\|)^2\Bigr).
\]
We square this bound and use $\|f\|_1^2 = \sqrt{2\pi}\,\beta$, $\gamma \le 1$, $\sum_a \|A^a\|^2 \le 1$, and $\int_a^\infty e^{-\beta^2 v^2/2}\,dv \le \frac{\sqrt{\pi/2}}{\beta} e^{-\beta^2 a^2 / 2}$ to obtain $\|K - K_W\| \le e^{-2\eta n}$ for all $n \ge 1$. For $K_W(t)$, expanding both Fourier integrals expresses $K_W(t)$ as a sum over $a$ and integral over $|\omega| \le W$ and $s, u \in \mathbb{R}$ of $A^{a\dagger}(t + s) A^a(t + u)$ with scalar weight of magnitude at most $|f(s) f(u)|/(2\pi)$. Applying Lemma~\ref{lem:evolved}(c) with $j = 5/2 \le 9$ and $\int |s f(s)|\,ds \le \beta \|f\|_1$, we find for every $t \in \mathbb{R}$,
\[
    \bigl\|[D, K_W(t)] Q_{5\lambda/2}\bigr\|
    \le \frac{2W \|f\|_1^2}{2\pi}\bigl(16 + 8\varepsilon n(|t| + \beta)\bigr) e^{-\eta n}.
\]
Since $\|H\| \le m + \|V\| \le (\Delta + \varepsilon_0)n$ by Proposition~\ref{prop:qltc-soundness}, we have $W \le C'_\beta n$, and therefore
\[
    \bigl\|[D, K_W(\pm t)] Q_{5\lambda/2}\bigr\| \le C''_\beta n^2(1 + |t|) e^{-\eta n},
    \qquad
    \bigl\|[D, (K - K_W)(\pm t)] Q_{5\lambda/2}\bigr\| \le 2 e^{-2\eta n} \le 2 e^{-\eta n}.
\]
Comparing with $1/t$ on $[\beta e^{-\eta n}, \beta]$ and exponential decay on $[\beta, \infty)$, we have
\[
    \frac{1}{\beta} \int_{\beta e^{-\eta n}}^\infty \frac{1 + t}{\sinh(2\pi t / \beta)}\,dt \le C'(1 + \eta n + \beta).
\]
Combining the $(0, t_0)$ and $[t_0, \infty)$ parts in~\eqref{eq:ckg-time} yields $\|[D, B_\gamma] Q_{5\lambda/2}\| \le C_\beta n^3 e^{-\eta n}$.
\end{proof}

\section{Proofs of KMS spectral-gap collapse and reachability invariance}\label{app:extra}

\begin{proof}[Proof of Theorem~\ref{thm:instantiation}\textup{(iii)}]
Suppose that $\mathcal{E}_{0 \to t} = e^{t\mathcal{L}}$ is generated by a time-independent Lindbladian $\mathcal{L}$ from Theorem~\ref{thm:instantiation}\textup{(ii)} satisfying KMS detailed balance with respect to $\sigma_\beta$. That is, $\mathcal{L}^\dagger$ is self-adjoint for $\langle A, B \rangle_{\sigma_\beta} = \operatorname{Tr}(\sigma_\beta^{1/2} A^\dagger \sigma_\beta^{1/2} B)$ and satisfies $\mathcal{L}(\Gamma_{\sigma_\beta}(A)) = \Gamma_{\sigma_\beta}(\mathcal{L}^\dagger(A))$, where $\Gamma_{\sigma_\beta}(A) := \sigma_\beta^{1/2} A \sigma_\beta^{1/2}$. If $\dim\ker(\mathcal{L}^\dagger) \ge 2$, then $\mathrm{gap}_{\mathrm{KMS}}(\mathcal{L}) = 0$ by definition. Otherwise $\ker(\mathcal{L}^\dagger) = \mathbb{C} I$ and $-\mathcal{L}^\dagger \ge g(I - \Pi_I)$ on $L^2(\sigma_\beta)$, where $g := \mathrm{gap}_{\mathrm{KMS}}(\mathcal{L}) > 0$ and $\Pi_I(A) = \operatorname{Tr}(\sigma_\beta A) I$.

For any initial state $\rho_0$, we set $Y_t := e^{t\mathcal{L}}(\rho_0) - \sigma_\beta$ and $A_t := \sigma_\beta^{-1/2} Y_t \sigma_\beta^{-1/2}$. Then $\operatorname{Tr}(\sigma_\beta A_0) = \operatorname{Tr}(Y_0) = 0$ and $A_t = e^{t\mathcal{L}^\dagger}(A_0)$ by KMS intertwining. Applying Schatten H\"older's inequality ($\frac{1}{4} + \frac{1}{2} + \frac{1}{4} = 1$) to $Y_t = \sigma_\beta^{1/4}(\sigma_\beta^{1/4} A_t \sigma_\beta^{1/4})\sigma_\beta^{1/4}$, we obtain
\[
    \|Y_t\|_1 \le \|\sigma_\beta^{1/4}\|_4\,\|\sigma_\beta^{1/4} A_t \sigma_\beta^{1/4}\|_2\,\|\sigma_\beta^{1/4}\|_4
    = (\operatorname{Tr}\sigma_\beta)^{1/2} \langle A_t, A_t \rangle_{\sigma_\beta}^{1/2}
    \le e^{-g t} \langle A_0, A_0 \rangle_{\sigma_\beta}^{1/2}.
\]
At $t = 0$, expanding $Y_0 = \rho_0 - \sigma_\beta$ yields
\[
    \langle A_0, A_0 \rangle_{\sigma_\beta}
    = \bigl\|\sigma_\beta^{-1/4}\rho_0\sigma_\beta^{-1/4}\bigr\|_2^2 - 1
    \le \|\sigma_\beta^{-1}\|\,\|\rho_0\|_2^2
    \le \|\sigma_\beta^{-1}\|.
\]
Since $0 \le H_0 \le m I \le \Delta n I$ (Proposition~\ref{prop:qltc-soundness}) and $\|V\| \le \varepsilon_0 n$, we have $\operatorname{spec}(H) \subseteq [-\varepsilon_0 n, (\Delta + \varepsilon_0)n]$. Thus $Z_\beta = \operatorname{Tr}(e^{-\beta H}) \le 2^n e^{\beta \varepsilon_0 n}$ and $\|e^{\beta H}\| \le e^{\beta(\Delta + \varepsilon_0)n}$, so
\[
    \|\sigma_\beta^{-1}\| = Z_\beta \|e^{\beta H}\| \le \exp\!\bigl((\log 2 + \beta(\Delta + 2\varepsilon_0))n\bigr) =: e^{\widetilde{C}_\beta n}.
\]
Choosing $\rho_0 \in \{\rho_0^{(x)}, \rho_0^{(y)}\}$ attaining $\|Y_t\|_1 \ge 1 - e^{-c n} \ge 1/2$ at $t = e^{c n}$ (from Section~\ref{sec:mixing-gap}), we obtain at fixed $\beta \ge \beta_0$,
\[
    \frac{1}{2} \le \exp\!\left(\frac{\widetilde{C}_\beta}{2} n - g e^{c n}\right),
    \qquad\text{so}\qquad
    g \le \left(\frac{\widetilde{C}_\beta}{2} n + \log 2\right) e^{-c n} \le e^{-c'' n}
\]
for every $0 < c'' < c$ and all sufficiently large $n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:barrier-commutator}]
We first verify that reachability representatives are unique up to stabilizers. Suppose $P \in \mathcal{P}_n$ is reached from $I$ by a single-qubit path $I = P_0, \dots, P_\ell = P$ of maximum energy at most $E_*$, with $\sigma(P) = j \in \Sigma_{\mathrm{reach}}$, and let $I = Q_0, \dots, Q_q = E_j$ be the defining path for $E_j$. Consider the concatenated sequence
\[
    I = P_0, P_1, \dots, P_\ell = P = Q_q^\dagger Q_q P,\; Q_q^\dagger Q_{q-1} P,\; \dots,\; Q_q^\dagger Q_0 P = E_j P.
\]
Because Pauli strings commute up to $\pm 1$, each step from $Q_q^\dagger Q_s P$ to $Q_q^\dagger Q_{s-1} P$ multiplies by the same single-qubit Pauli up to phase as $Q_s \mapsto Q_{s-1}$, and its syndrome is $\sigma(Q_q^\dagger Q_s P) = j \oplus \sigma(Q_s) \oplus j = \sigma(Q_s)$ of energy $E(Q_s) \le E_*$. Thus $E_j P \in \mathcal{N}(\mathcal{S})$ is reached from $I$ by a single-qubit path of maximum energy at most $E_* < E_{\mathrm{bar}}$, so~\eqref{eq:pauli-barrier} forces $E_j P \in \langle i\rangle \mathcal{S}$.

By linearity, it suffices to show $[D_{\mathrm{reach}}, F \otimes I_R](\Pi_j \otimes I_R) = 0$ for every Pauli string $F \in \mathcal{P}_n$ with $\operatorname{wt}(F) \le r_*$ and every $j \in \operatorname{im}(\sigma)$ with $|j| \le h n$. Write $F = q_1 \cdots q_s$ as a product of $s \le r_*$ single-qubit Paulis, and set $j' := j \oplus \sigma(F)$, so that $F \Pi_j = \Pi_{j'} F \Pi_j$. Each single-qubit multiplication shifts energy by at most $\Delta$, so every intermediate syndrome $j \oplus \sigma(q_1 \cdots q_t)$ ($0 \le t \le s$) has energy at most $|j| + r_* \Delta \le h n + r_* \Delta \le E_*$ by~\eqref{eq:barrier-gap}.

\emph{Case 1: $j \in \Sigma_{\mathrm{reach}}$.} Appending $E_j q_1, \dots, E_j F$ to the path for $E_j$ builds a single-qubit path to $E_j F$ of maximum energy at most $E_*$. Thus $j' = \sigma(E_j F) \in \Sigma_{\mathrm{reach}}$, and uniqueness gives $E_{j'} E_j F \in \langle i\rangle \mathcal{S}$, so $E_{j'} F E_j = \omega S$ for a phase $\omega \in \{\pm 1, \pm i\}$ and $S \in \mathcal{S}$. Setting $W_l := E_l W$ (so $\Pi_l = W_l W_l^\dagger$ and $S W = W$), we have $F W_j = \omega W_{j'}$ and $F \Pi_j = \omega W_{j'} W_j^\dagger$. Since $D_{\mathrm{reach}}(\Pi_l \otimes I_R) = (W_l \otimes I_R) A (W_l^\dagger \otimes I_R)$ for $l \in \Sigma_{\mathrm{reach}}$, we compute
\begin{align*}
    D_{\mathrm{reach}} (F \otimes I_R) (\Pi_j \otimes I_R)
    &= \omega (W_{j'} \otimes I_R) A (W_{j'}^\dagger W_{j'} W_j^\dagger \otimes I_R)
    = \omega (W_{j'} \otimes I_R) A (W_j^\dagger \otimes I_R) \\
    &= (F W_j \otimes I_R) A (W_j^\dagger \otimes I_R)
    = (F \otimes I_R) D_{\mathrm{reach}} (\Pi_j \otimes I_R).
\end{align*}

\emph{Case 2: $j \notin \Sigma_{\mathrm{reach}}$.} Then $j' \notin \Sigma_{\mathrm{reach}}$ as well: if $j' \in \Sigma_{\mathrm{reach}}$ via a path of maximum energy at most $E_*$ ending at $P_\ell$ with $\sigma(P_\ell) = j'$, then appending the reversed steps $q_s, \dots, q_1$ visits intermediate syndromes $j' \oplus \sigma(q_s \cdots q_{t+1}) = j \oplus \sigma(q_1 \cdots q_t)$ of energy at most $|j| + r_* \Delta \le E_*$, reaching $j$ and contradicting $j \notin \Sigma_{\mathrm{reach}}$. For every $l \notin \Sigma_{\mathrm{reach}}$, Equation~\eqref{eq:reach-decoder} yields
\[
    D_{\mathrm{reach}} (\Pi_l \otimes I_R) = \Pi_l \otimes \widetilde{A}, \qquad \widetilde{A} := \operatorname{Tr}_{\mathrm{log}}\!\bigl[(\tau_0 \otimes I_R) A\bigr] \in \mathcal{B}(\mathcal{H}_R),
\]
independent of $l$. Since both $j, j' \notin \Sigma_{\mathrm{reach}}$, we obtain
\[
    D_{\mathrm{reach}} (F \otimes I_R) (\Pi_j \otimes I_R)
    = D_{\mathrm{reach}} (\Pi_{j'} F \Pi_j \otimes I_R)
    = (\Pi_{j'} F \Pi_j) \otimes \widetilde{A}
    = (F \otimes I_R) D_{\mathrm{reach}} (\Pi_j \otimes I_R).
\]
Summing over all $|j| \le h n$ completes the proof.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{DRLV26}

\bibitem[AE15]{AE15}
D.~Aharonov and L.~Eldar,
\emph{Quantum locally testable codes},
SIAM J.\ Comput.\ \textbf{44} (2015), no.~5, 1230--1262, arXiv:1310.5664,
\href{https://doi.org/10.1137/140975498}{doi:10.1137/140975498}

\bibitem[BDL26]{BDL26}
S.~Balasubramanian, M.~Davydova, and T.-C.~Lin,
\emph{A passive self-correcting quantum memory in three dimensions},
arXiv:2605.10943v1 (2026).

\bibitem[BHM10]{BHM10}
S.~Bravyi, M.~B.~Hastings, and S.~Michalakis,
\emph{Topological quantum order: stability under local perturbations},
J.\ Math.\ Phys.\ \textbf{51} (2010), no.~9, 093512, arXiv:1001.0344,
\href{https://doi.org/10.1063/1.3490195}{doi:10.1063/1.3490195}

\bibitem[CKG25]{CKG25}
C.-F.~Chen, M.~J.~Kastoryano, and A.~Gily\'en,
\emph{An efficient and exact noncommutative quantum {G}ibbs sampler},
arXiv:2311.09207v2 (2025).

\bibitem[CHLT26]{CHLT26}
Y.~Chen, M.~M.-Y.~Huang, Y.~Liu, and E.-C.~Tang,
\emph{Cubical sheaf complexes with constant expansion with applications to asymptotically good {qLTCs}},
arXiv:2609.28028v1 (2026).

\bibitem[DKLP02]{DKLP02}
E.~Dennis, A.~Kitaev, A.~Landahl, and J.~Preskill,
\emph{Topological quantum memory},
J.\ Math.\ Phys.\ \textbf{43} (2002), no.~9, 4452--4505, arXiv:quant-ph/0110143,
\href{https://doi.org/10.1063/1.1499754}{doi:10.1063/1.1499754}

\bibitem[DRLV26]{DRLV26}
W.~{De Roeck}, A.~Lucas, and N.~Vandenbosch,
\emph{Robust thermal topological order in sound quantum codes},
arXiv:2612.17064v1 (2026).

\bibitem[DLV24]{DLV24}
I.~Dinur, T.-C.~Lin, and T.~Vidick,
\emph{Expansion of high-dimensional cubical complexes: with application to quantum locally testable codes},
Proc.\ 65th Annual IEEE Symposium on Foundations of Computer Science (FOCS), 2024, pp.~379--385, arXiv:2402.07476v3,
\href{https://doi.org/10.1109/FOCS61266.2024.00031}{doi:10.1109/FOCS61266.2024.00031}

\bibitem[GGJ26]{GGJ26}
W.~Gay and F.~{Granha Jeronimo},
\emph{Asymptotically good quantum locally testable codes},
arXiv:2609.20780v2 (2026).

\bibitem[Hay26]{Hay26}
P.~Hayden,
\emph{Robust passive quantum memory in three dimensions, {P}art {I}: Thermal and zero-temperature perturbative stability},
arXiv:2611.21749v1 (2026).

\bibitem[HGL24]{HGL24}
Y.~Hong, J.~Guo, and A.~Lucas,
\emph{Quantum memory at nonzero temperature in a thermodynamically trivial system},
arXiv:2403.10599v3 (2025).

\bibitem[LMF26]{LMF26}
J.~Liu, D.~Ma, and J.~Fang,
\emph{Robust quantum memory in thermal equilibrium},
arXiv:2611.36879v1 (2026).

\bibitem[Luc26]{Luc26}
A.~Lucas,
\emph{Robust emergent symmetry at finite energy density in quantum {LDPC} codes with linear confinement},
arXiv:2612.20977v1 (2026).

\bibitem[RPBK26]{RPBK26}
T.~Rakovszky, B.~Placke, N.~P.~Breuckmann, and V.~Khemani,
\emph{Bottlenecks in quantum channels and finite temperature phases of matter},
arXiv:2412.09598v2 (2026).

\bibitem[YLKR26]{YLKR26}
C.~Yin, Y.~Li, V.~Khemani, and T.~Rakovszky,
\emph{Provably stable quantum thermal phases of matter},
arXiv:2612.17294v1 (2026).

\end{thebibliography}
\end{document}